\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \par{\raggedright\url{#3}.\par}}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\G}{\Gamma}
\newcommand{\C}{\mathcal C}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\B}{\mathcal B}
\newcommand{\gap}{3-2\sqrt2}
\newcommand{\f}{\varphi}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\F}{\mathcal F}
\newcommand{\Pp}{\mathcal P}

\newcommand{\lab}{\ell}
\newcommand{\ol}{\overline}

\hypersetup{
  pdftitle={Invariant bond thresholds on Cayley graphs},
  pdfauthor={Formal Network Science},
  pdfsubject={The sharpness question of Benjamini, Lyons, Peres and Schramm},
  pdfkeywords={Invariant percolation, Cayley graphs, isoperimetric constants, mass transport, correlated sampling}
}

\title[Invariant bond thresholds on Cayley graphs]{Invariant bond thresholds on Cayley graphs}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Benjamini, Lyons, Peres and Schramm asked whether the
supremum $a$ of finite mean degrees is the sharp expected-degree
threshold for invariant bond percolation on every nonamenable
Cayley graph. We give a negative answer at the smallest possible
degree. On a cubic tree of decagons, $a=27/11$ but the
finite-cluster threshold is $b=12/5$. A finite subgraph can
exploit parts of a decagon that cannot be used together in an
invariant partition. For every infinite Cayley graph we determine
the range of mean degrees at each prescribed probability of an
infinite root cluster. At probability $\theta<1$ the strict
upper endpoint is $(1-\theta)b+\theta d$, where $d$ is the
degree. This improves the finite-set bound whenever $b<a$.
Normalized by $d$,
the possible pairs $(a/d,b/d)$ approach exactly the region
$x/(2-x)\le y\le x$, $0\le x\le1$, uniformly at each sufficiently
large degree. Shared random priorities give the lower curve,
and Cayley graphs built from finite selection problems attain it
in the limit. On virtually free groups finite linear programs
compute both thresholds. On a free group of rank two we relate
their equality to tiling the integers.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{The question}
Suppose that some links of an infinite network are open. A
cluster is a set of vertices connected to one another by open
links, maximal with that property. Can all clusters be finite
even if a typical vertex has many open links? The answer
depends on what a typical vertex means. Here every translation
of the network must give the same probability law. The links
may be arbitrarily dependent.

A natural benchmark is the highest average degree one can see
in a finite part of the network. A finite cluster cannot beat
this benchmark on average. But one dense piece need not fit
together with other dense pieces to cover the network. That
distinction is the issue in a question of Benjamini, Lyons,
Peres and Schramm~\cite[p.~35]{BLPS}.

Let $X$ be the Cayley graph of a group $\G$ with finite symmetric
generating set $S$ that omits the identity $o$. Join $g$ to $gs$
for $s\in S$. Write $d=|S|>0$. For a finite nonempty vertex set
$K$, let $e(K)$ count its induced edges and $\partial_E K$ the
edges with just one endpoint in $K$. Define
\[
 a=a(X)=\sup_K\frac{2e(K)}{|K|},
 \qquad b=b(X)=\sup_\omega \E\deg_\omega(o).
\]
The second supremum ranges over random edge sets invariant in law
under all left translations of $\G$, with finite clusters almost
surely. Isolated vertices count as clusters. We impose no
independence condition. Counting incidences gives
\begin{equation}\label{eq:isoperimetry}
 d-a=\iota_E(X):=\inf_K\frac{|\partial_E K|}{|K|}.
\end{equation}
Thus $X$ is nonamenable precisely when $a<d$.

Benjamini, Lyons, Peres and Schramm \cite[Theorems 1.2 and 2.4]{BLPS}
proved that on a nonamenable Cayley graph, every invariant bond
percolation of expected degree at least $a$ has an infinite cluster
with positive probability. For regular trees this threshold is
sharp by H\"aggstr\"om \cite{Hagg}.
Their question can be stated as follows.

\smallskip
\noindent\emph{Does $b=a$ hold for every nonamenable Cayley graph?}

\subsection{The answer}
The bound is not always sharp. A counterexample exists at
degree three, the smallest degree of an infinite nonamenable
Cayley graph.

\begin{mainanswer}\label{thm:degreeThree}
There is an infinite cubic Cayley graph, the tree of decagons
in Section~\ref{sec:cubic}, with
\[
       \iota_E=\frac6{11},\qquad a=\frac{27}{11},\qquad b=\frac{12}5 .
\]
Every invariant bond percolation of expected degree at least
$12/5$ on this graph has an infinite cluster with positive
probability. There are invariant laws with only finite clusters
and expected degree arbitrarily close to $12/5$ from below.
\end{mainanswer}

Here $a-b=3/55>0$. In particular, taking a target strictly
between $12/5$ and $27/11$ makes percolation unavoidable even
though that target lies below the proposed sharp threshold.
This is an expected-degree question for invariant laws. The
critical probability for independent bonds is a different
quantity.

\subsection{Extensions for a fixed graph}

The probability of seeing an infinite cluster from the root
contains more information than its mere existence. Let
$\mathcal D_X(\theta)$ be the set of possible expected
degrees when $\PP(o\text{ lies in an infinite cluster})=\theta$.
Invariance and countability imply that $\theta=0$ exactly
when almost surely all clusters are finite.
\begin{equation}\label{thm:zeroProfile}
           \mathcal D_X(0)=\{\E\deg_\omega(o):
            \omega\text{ has only finite clusters a.s.}\},
\end{equation}
where the laws on the right are invariant.

\begin{extension}[The full interval]\label{thm:rootInterval}
For every infinite Cayley graph,
\[
 \mathcal D_X(\theta)=
 \begin{cases}
  [2\theta,(1-\theta)b+\theta d), &0\le\theta<1,\\
  [2,d], &\theta=1 .
 \end{cases}
\]
In particular
\begin{equation}\label{thm:infiniteProfile}
 \sup\mathcal D_X(\theta)=(1-\theta)b+\theta d ,
\end{equation}
and the supremum is attained exactly when $\theta=1$.
\end{extension}

The lower endpoint follows from~\cite[Theorem~6.1]{BLPS}.
The upper endpoint uses the true finite-cluster threshold
even for laws in which finite and infinite clusters coexist.
If $b<d$ and the expected degree is $z<d$, then
$\theta>(z-b)/(d-b)$, and the line is approached by mixing
finite-cluster laws with the fully open graph. In particular
$b$ itself forces percolation.

How large can the gap between $a$ and $b$ be? The next
bounds apply without knowing any details of the graph beyond
$d$ and $a$.

\begin{extension}[Universal comparison]\label{thm:universal}
For every $X$ as above,
\[
 0<a\le d,\qquad \frac{da}{2d-a}\le b\le a,\qquad
 \frac a2<b,\qquad a-b\le(\gap)d .
\]
\end{extension}

\begin{extension}[Strict comparison]\label{thm:strictBound}
On each nonamenable Cayley graph,
\[
 b\ \ge\ \frac{da}{2d-a}+\frac18(2d)^{-1/(1-a/d)}
    \ >\ \frac{da}{2d-a},
 \qquad a-b<(\gap)d .
\]
\end{extension}

When $X$ is amenable, Theorem~\ref{thm:universal} gives $b=a=d$.

\begin{extension}[Stopping the priority rule]\label{thm:optimizedBound}
Suppose that $X$ is infinite. For $u\ge0$ write
\[
 L(u)=\frac{da}{2d-a}\big(1-e^{-(2-a/d)u}\big)+2e^{-u}.
\]
Then
\begin{equation}\label{thm:partialPriority}
 b\ge L(u),\qquad b>L(u)\ \text{if }a>2 .
\end{equation}
If $a<d$, put $\beta=1-a/d$. Then
\[
  b\ge \max_{u\ge0} L(u)
     =\frac{da}{2d-a}+\frac{2\beta}{1+\beta}
                  (a/2)^{-1/\beta}\ge 2 .
\]
Equality between $b$ and this maximum holds exactly when $a=2$.
\end{extension}

The term $2e^{-u}$ accounts for vertices still waiting for a cell
when we stop the priority rule. A finite set of mean degree
above two gives a further gain, quantified in
\eqref{thm:bonusBound}.

\subsection{Extensions across graphs and degrees}

\begin{extension}[Products and gaps at each degree]\label{thm:addThresholds}
For a Cayley graph $X$ write $T(X)=(d,a,b)$. For the
Cartesian product of any such graphs,
\begin{equation}\label{thm:productThresholds}
               T(X\mathbin{\square} Y)=T(X)+T(Y).
\end{equation}
In particular, for every $d\ge3$ there exists
a nonamenable Cayley graph with
\begin{equation}\label{thm:everyDegreeGap}
              a=d-6/11,\qquad b=d-3/5 .
\end{equation}
\end{extension}

There are larger gaps. For example, using the free product
$C_3*C_2$ and the four generators $u^{-1}tv$ with
$u,v\in C_3\setminus\{1\}$ and $t$ generating $C_2$ gives
\begin{equation}\label{thm:degreeFour}
          d=4,\qquad a=16/5,\qquad b=28/9 .
\end{equation}
This is a member of a family computed in
Theorem~\ref{thm:strictGap}. A single dense set can use
two positions in a fiber of size three. A partition has
to account for the remaining position as well.

\begin{extension}[Limit region]\label{thm:closedRegion}
A pair $(x,y)$ is a limit of $(a/d,b/d)$ along nonamenable Cayley
graphs with $d\to\infty$ if and only if
\[
 0\le x\le1,\qquad \f(x):=\frac{x}{2-x}\le y\le x .
\]
\end{extension}

Here and below convergence means that for every $\varepsilon>0$
and every prescribed degree bound one can exceed the bound while
approximating each coordinate within $\varepsilon$.

\begin{extension}[Uniform approximation at prescribed degree]\label{thm:uniformRegion}
Given any $\varepsilon>0$, every sufficiently large degree $d$
works simultaneously for all points $(x,y)$ of the region
in Theorem~\ref{thm:closedRegion}. More precisely, for each
such point there is a nonamenable Cayley graph of degree
\emph{exactly} $d$ such that
\begin{equation}\label{thm:exactDegreeRegion}
            |a/d-x|<\varepsilon,\qquad |b/d-y|<\varepsilon .
\end{equation}
Conversely, only points of this region admit such approximations
for every $\varepsilon$ at all sufficiently large degrees.
\end{extension}

Consequently no universal factor larger than $1/2$ can replace
$1/2$ in the bound $b>a/2$. The maximum possible normalized
difference has supremum $3-2\sqrt2$. We give the precise
statements in Section~\ref{sec:end}.

\subsection{Extensions on virtually free groups}

Can one determine the threshold for a particular generating
set? The answer is affirmative on a virtually free group,
that is, a group with a free subgroup of finite index. Here
a \emph{periodic law} is the uniform distribution on a nonempty
finite list of partitions into finite cells, permuted by
translations. Repeated entries are allowed. We open all edges
within each cell. The expected degree equals
\begin{equation}\label{eq:virtDegree}
              \sum_{s\in S}\PP(1\sim s),
\end{equation}
where $\sim$ means membership in the same cell. Optimizing
a linear test over periodic laws gives the same supremum as
optimizing over single finite orbits.

In the description of a
virtually free group we take as given a free subgroup of finite
index with a finite basis, coset representatives and the
transition table for $S$ specified in Section~\ref{sec:windows}.
The trivial subgroup is allowed.

\begin{extension}\label{thm:virtuallyFree}
For every such presentation, $a$ is the minimum of the rational
linear program \eqref{eq:virtCone} and $b$ is the maximum of
\eqref{eq:virtValue} subject to \eqref{eq:virtBalance}. In
particular $a,b,\iota_E$ are rational and computable. The
supremum in \eqref{eq:virtDegree} is unchanged on restricting to
periodic laws.
\end{extension}

The maximum here is in the program. On an infinite graph no
finite-cluster law attains $b$ (see Section~\ref{sec:cubic}).
The reason one can nevertheless use a fixed program is a
description of all finite observations of a partition.

For a finite list $q=(q_i)_{i\in I}$ of elements of $\G$, its
\emph{pattern} is the matrix $(\ind_{\{q_i\sim q_j\}})_{i,j\in I}$.
Let $\F(q)$ be the set of its distributions under invariant
finite-cell partitions, and $\Pp(q)$ the subset given by periodic
laws. We use the usual Euclidean topology on these vectors. Both
repetitions and the empty list are allowed.

\begin{extension}\label{thm:marginalExact}
On a finitely generated virtually free group,
\[
 \ol{\Pp(q)}=\ol{\F(q)}=\Phi_q(\B),
\]
where $\B$ is the rational polytope \eqref{eq:virtBalance} for
a window covering the edge and observation tables and $\Phi_q$
is the rational linear map \eqref{eq:virtProjection}. This is a
compact rational polytope computable from the presentation and
words for the $q_i$.
\end{extension}

\begin{corollary}\label{cor:signedOptimum}
For any rational-valued test of the pattern the supremum of its
expectation over either class of laws is rational. This value is
attained at a rational point of the program.
\end{corollary}

The test may penalize identifications as well as reward them.
The approximation must therefore preserve inequalities of
labels within each observed window.

\subsection{Extensions on a free group of rank two}

Even without torsion, a change of generators can determine
whether the finite-set bound is sharp. The test below turns
equality of thresholds into a question about covering the
integer line with disjoint copies of a finite set.

Write $F_2=\langle u,v\rangle$. Let $A$ be a finite subset of
the nonnegative integers, with $0\in A$ and $\gcd A=1$. Put
$k=|A|$ and consider the symmetric set
\begin{equation}\label{eq:generators}
 S_A=\{u^jv^\epsilon u^{-i}:i,j\in A,\ \epsilon=\pm1\}.
\end{equation}
A \emph{packing} is a set $T\subseteq\Z$ such that the translates
$t+A$, $t\in T$, are pairwise disjoint. A packing covering
$\Z$ is a \emph{tiling}. Write $\rho_L(T)$ for the fraction of
$0,\ldots,L-1$ covered, and put
\[
 \delta(A)=\sup\{\rho_P(T):P\ge1,\ T\text{ a packing},\ T+P=T\}.
\]
The normalization is by covered points, so the density of
starts in such a packing is $\rho_P(T)/k$.

\begin{extension}\label{thm:tilingCriterion}
In $\operatorname{Cay}(F_2,S_A)$ the finite-set bound is
$a=2k$. The threshold $b$ is rational, is approached by
periodic laws, and satisfies
\[
 b=2k\quad\Longleftrightarrow\quad A\text{ tiles }\Z .
\]
\end{extension}

\begin{corollary}\label{cor:packingBounds}
The density $\delta=\delta(A)$ equals one exactly when $A$
tiles $\Z$, and
\[
 \frac{2k}{2k-1}(1-\delta)\ \le\ 2k-b\
 \le\ (2k-2)(1-\delta).
\]
\end{corollary}

\begin{extension}\label{thm:rankTwoExact}
The set $A=\{0,1,3\}$ does not tile $\Z$. In the
degree-$18$ Cayley graph of $F_2$ with generators
\eqref{eq:generators},
\[
 a=6,\qquad b=\frac{104}{19},\qquad \iota_E=12.
\]
The supremum $b$ over invariant finite-cluster bond laws
is approached by periodic laws and is never attained.
\end{extension}

For comparison, the ordinary basis generators give $a=b=2$
by the bound on finite subtrees and the estimate $b\ge2$ from
\eqref{thm:partialPriority}.

\subsection{Prior work}
The mass-transport bound $b\le a$ appears in
\cite[Section 2]{BLPS} and \cite[Theorem 8.16]{LP}.
In the language of Aldous and Lyons \cite[Section 8]{AL},
$b=\alpha(\mu)$ for the law $\mu$ of the rooted Cayley graph,
so $d-b$ is its invariant edge-isoperimetric constant.
Indeed, forgetting the labels of a translation-invariant
percolation gives a unimodular network by mass transport.
Conversely, \cite[Theorem 3.2]{AL} lifts a unimodular marking of
the fixed graph to an automorphism-invariant law. This preserves the expected degree.
Proposition 8.3 of \cite{AL} gives
the isoperimetric identity. The question therefore compares the
ordinary and invariant edge-isoperimetric constants of the same graph.

For the lower endpoint of Theorem~\ref{thm:rootInterval},
Benjamini, Lyons, Peres and Schramm~\cite[Theorem~6.1]{BLPS}
give a conditional mean degree of at least two on infinite
clusters for the action here, and a law attaining two with
all clusters infinite. For the other endpoint, their
Remark~2.8 bounds the conditional mean on finite clusters
strictly by $a$ in the nonamenable setting. That gives an
upper bound using $a$ where \eqref{thm:infiniteProfile} uses
$b$. The bounds differ even in degree three. The case
$\theta=0$ has its own history. Lyons and Peres
\cite[Exercise~8.35 and its comment]{LP} credit
H\"aggstr\"om (1997, private communication) with the strict
improvement of a given finite-cluster law. We prove this by a merger
and impose an additional constraint on the infinite clusters
to handle $0<\theta<1$.

These thresholds concern arbitrary invariant edge laws.
Koz\'akov\'a \cite{Koz} studies independent percolation on free
products with the union of the factor generating sets.
The isoperimetric bounds for invariant forests in \cite{LPV}
and the relation between cost and measured isoperimetry in \cite{PV}
concern other extremal problems. Here the generating set is fixed
and cycles inside finite clusters are allowed.

The difficulty of exact Cheeger constants, even for quite
explicit groups, is discussed by Kassabov and Pak
\cite[Section~6.1]{KP}. The finite-set problem here is amenable to
tree recursion. We give a linear certificate on half-trees.
The invariant problem additionally requires a consistent
partition, including cells of arbitrarily large diameter.

For shifts over free groups, Bowen
\cite[Theorem 3.4]{Bowen03} proved periodic approximation with
prescribed local support. His weight equations
\cite[Lemmas 2.2 and 2.3]{Bowen} supply the matching step below.
Piantadosi \cite[Theorems 3.4 and 3.6]{Piantadosi} gives a
linear criterion for periodic points. The preprint
\cite[Proposition 3 and the discussion following it]{Li}
uses local frequencies on certain virtually free groups and
explains the coset reduction to a free group.

In fact, periodic approximation of finite-cell laws by itself
follows by imposing a diameter bound. Replace cells of excessive
diameter by singletons, an operation with vanishing effect on any
fixed observation. Under a fixed bound one can record the entire
cell of each vertex relative to that vertex. Membership and
agreement of these lists at members of the same cell are
finite-range constraints. Grouping the lists by cosets gives
a shift of finite type on the free tree. Apply Bowen's theorem,
approximate the weights of the finite orbits by rational
weights, and average over cosets. This uses larger alphabets
as the diameter grows.

\subsection{Proof strategy}
In the cubic example each vertex belongs to a decagon.
Neighboring decagons are linked in pairs of edges, and
contracting the decagons and identifying parallel edges gives
a tree. For a dense finite set it is efficient to take whole
decagons near the center and a short path in each decagon on
the boundary. To bound an invariant partition, we have to
account for how \emph{all} the pieces share a decagon. An
integer rounding in this local calculation is responsible
for the gap.

To control mixed laws we attach finite pieces to vertices
in infinite clusters and then cut the infinite clusters by
an independent finite partition. The cost of the cuts is
proportional to the probability that the root belongs to an
infinite cluster. A local merger makes the resulting bound
strict when this probability is less than one.

The comparison from below uses the minimum-priority rule for
Jaccard similarity \cite{Broder}. Given a finite set $K$, each
vertex selects a translate of $K$ containing it, using common
random priorities. We improve the resulting partition by allowing
isolated vertices to switch labels. To prove sharpness, we encode
a finite selection problem in a group. Large finite sets can use
all the directions through a specified label. In a partition,
different pieces compete for these directions. A bound on selector
agreement \cite{AS,Bavarian} estimates the resulting loss.
The main construction in Section~\ref{sec:mixture} permits different
intersection sizes while keeping the graph regular and Cayley.

The point of Theorem~\ref{thm:marginalExact} is the fixed
polytope for an observation. We attach a direction to each
visible cell and impose an orientation rule wherever the cell
has a common witness in neighboring windows. The rule alone can
allow an infinite chain of witnesses. A finite cyclic coordinate
cuts the chains, and transporting labels back to a common
reference point prevents accidental identifications.
Section~\ref{sec:marginals} relates the result to amenable
invariant random equivalence relations and explains the
obstruction on groups containing $\Z^2$.

\section{Proof of the main theorem}\label{sec:cubic}

\subsection{Finite cells and transport}\label{sec:general}
A partition $\C$ of the vertices into finite cells gives a bond
percolation by opening all edges with both endpoints in the same
cell. Denote the cell of $v$ by $\C(v)$. Write
$D_{\C}(v)$ for the number of neighbors of $v$ in $\C(v)$.

\begin{lemma}\label{lem:completion}
Every invariant random partition into finite cells yields an
invariant bond percolation with finite clusters and root degree
$D_{\C}(o)$. Conversely every invariant finite-cluster bond law is
dominated in expected degree by such a partition.
\end{lemma}
\begin{proof}
The first assertion holds even for disconnected cells, since every
cluster stays inside one cell. For the converse take the clusters
as cells and open any missing internal edges.

For clarity, the canonical spaces are the edge configurations and
the partitions recorded by their cell at each vertex, with the
product $\sigma$-fields. The group, its finite subsets and its
finite paths are countable. Connectivity is measurable by the
path description, and equality of a cluster to a given finite set
is measurable by checking membership at each vertex. Restrict a
finite-cluster law to the invariant conull event of all clusters
being finite. The resulting cell map is measurable and commutes
with translations. This also explains why it suffices, on an
arbitrary probability space, to realize each translation by a
measure-preserving measurable bijection with measurable inverse.
The induced law is invariant, and on its canonical space the
translations themselves give such bijections.
\end{proof}

For later use recall the elementary mass-transport formula. For a
nonnegative diagonally left-invariant function $F$ on pairs in a
countable group, inversion of the summation index gives
\begin{equation}\label{eq:transport}
 \sum_g F(o,g)=\sum_g F(g,o).
\end{equation}
Apply this with $F(v,w)$ equal to the expected amount $v$ sends
to $w$ when $v$ divides its internal degree equally among its
cellmates, including itself. By Tonelli's theorem
\[
 \E D_{\C}(o)=\E\frac{2e(\C(o))}{|\C(o)|}\le a.
\]
Lemma~\ref{lem:completion} gives $b\le a$.

\subsection{Choosing a translate}\label{sec:priority}
For a fixed nonempty finite $K$ of size $N$, give each $g\in\G$
an independent uniform priority in $[0,1]$. The candidate centers
at vertex $v$ form the set
\[
 A_v=\{g:v\in gK\}=vK^{-1}.
\]
Use the center of least priority in $A_v$ as the label of $v$.
Equal labels form cells contained in translates of $K$.
On ties use the whole set of minimizers as the label.
This rule is measurable, and the left action on priorities
$(h\xi)(g)=\xi(h^{-1}g)$ carries cells to their translates and
preserves the product law. Related constructions use random
translates for amenability \cite[Section 5]{BLPS} and least marks
on a sparse collection of translates for finite invariant random
equivalence relations \cite[Section 5]{JMPW}.

\subsection{Nonattainment}

\begin{proposition}[{\cite[Exercise~8.35]{LP}}]\label{prop:nonattainment}
On an infinite Cayley graph every invariant finite-cluster bond
law admits another such law of strictly greater expected degree.
\end{proposition}
\begin{proof}
Pass to the finite-cell partition of Lemma~\ref{lem:completion}.
For some $s\in S$ there is positive probability that $o$ and $s$
lie in distinct cells. Otherwise, by translation invariance and
countability, almost surely every edge would have both ends in
the same cell. Connectedness would give a single infinite cell.
By countability again, there is a fixed finite $K$ such that
the cells at $o$ and $s$ are distinct and have union $K$ with
positive probability.

Independently sample the translate partition for this $K$.
A sampled cell that is a union of whole original cells replaces
those cells by their union. Leave the rest unchanged.
The product action preserves the law and the merging rule
commutes with translations. With positive probability the
identity has lowest priority on the finite set
$\bigcup_{v\in K} A_v$. Then every vertex of $K$ chooses the
identity, and no other vertex can do so. On the intersection
of these independent events the partition gains the root edge
toward $s$. It loses no internal edge.
\end{proof}

On every infinite Cayley graph, $b$ is therefore the sharp threshold
with the weak inequality in the question. Every invariant bond law
of expected degree at least $b$ has an infinite cluster with positive
probability.

\subsection{A tree of decagons}
Let $T$ be the free product of the involutions $t_i$,
$i\in\Z/5\Z$. Use its tree with edges $x\leftrightarrow t_i x$.
At every $x$ place a decagon with positions $j\in\Z/10\Z$ in
cyclic order. The pair
\[
 P_i=\{2i,2i+3\}
\]
is called port $i$. These pairs partition the positions.
Along the tree edge from $x$ to $t_i x$, join each position of
$P_i$ to the same position at the other end. This defines the
tree of decagons, with a unique external edge at every vertex.

\begin{figure}[htb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(266,120)
\small
\thinlines
\qbezier[17](91,96)(91,60)(91,24)
\qbezier[17](108,46)(73.5,35)(39,24)
\qbezier[17](65,15)(43.5,44.5)(22,74)
\qbezier[17](22,46)(43.5,75.5)(65,105)
\qbezier[17](39,96)(73.5,85)(108,74)
\thicklines
\qbezier(91,96)(99.5,85)(108,74)
\qbezier(108,74)(108,60)(108,46)
\qbezier(108,46)(99.5,35)(91,24)
\qbezier(91,24)(78,19.5)(65,15)
\qbezier(65,15)(52,19.5)(39,24)
\qbezier(39,24)(30.5,35)(22,46)
\qbezier(22,46)(22,60)(22,74)
\qbezier(22,74)(30.5,85)(39,96)
\qbezier(39,96)(52,100.5)(65,105)
\qbezier(65,105)(78,100.5)(91,96)
\put(91,96){\line(1,0){84}}
\put(91,24){\line(1,0){84}}
\qbezier(175,96)(166.5,85)(158,74)
\qbezier(158,74)(158,60)(158,46)
\qbezier(158,46)(166.5,35)(175,24)
\thinlines
\qbezier(177,23.3)(188,19.5)(199,15.7)
\qbezier(203,15.7)(214,19.5)(225,23.3)
\qbezier(228.3,25.7)(235.5,35)(242.7,44.3)
\qbezier(244,48)(244,60)(244,72)
\qbezier(242.7,75.7)(235.5,85)(228.3,94.3)
\qbezier(225,96.7)(214,100.5)(203,104.3)
\qbezier(199,104.3)(188,100.5)(177,96.7)
\put(91,96){\circle*{4}}\put(108,74){\circle*{4}}
\put(108,46){\circle*{4}}\put(91,24){\circle*{4}}
\put(65,15){\circle*{4}}\put(39,24){\circle*{4}}
\put(22,46){\circle*{4}}\put(22,74){\circle*{4}}
\put(39,96){\circle*{4}}\put(65,105){\circle*{4}}
\put(175,96){\circle*{4}}\put(158,74){\circle*{4}}
\put(158,46){\circle*{4}}\put(175,24){\circle*{4}}
\put(201,15){\circle{4}}\put(227,24){\circle{4}}
\put(244,46){\circle{4}}\put(244,74){\circle{4}}
\put(227,96){\circle{4}}\put(201,105){\circle{4}}
\put(98,105){\makebox(0,0){$0$}}\put(118,78){\makebox(0,0){$1$}}
\put(118,42){\makebox(0,0){$2$}}\put(98,15){\makebox(0,0){$3$}}
\put(65,5){\makebox(0,0){$4$}}\put(32,15){\makebox(0,0){$5$}}
\put(12,42){\makebox(0,0){$6$}}\put(12,78){\makebox(0,0){$7$}}
\put(32,105){\makebox(0,0){$8$}}\put(65,115){\makebox(0,0){$9$}}
\put(168,105){\makebox(0,0){$0$}}\put(148,78){\makebox(0,0){$1$}}
\put(148,42){\makebox(0,0){$2$}}\put(168,15){\makebox(0,0){$3$}}
\end{picture}
\caption{A full decagon and a leaf piece across the tree edge
of label $0$. Dotted chords on the left mark the pairs in the
ports. Only solid lines are graph edges. The filled vertices
on the right form a shortest path between the matched positions.}
\label{fig:decagons}
\end{figure}

\begin{lemma}\label{lem:decagonModel}
The tree of decagons is a cubic Cayley graph whose group of
translations contains all shifts $(x,j)\mapsto(xz,j)$, $z\in T$.
\end{lemma}
\begin{proof}
The permutations $j\mapsto j+2$ and $j\mapsto1-j$ generate a
dihedral group $D_5$ of order ten acting regularly on the
positions. They permute the ports by $i\mapsto i+1$ and
$i\mapsto-i-1$, respectively. Hence $D_5$ acts on $T$ by
permuting the involutions. Identify
\[
 T\rtimes D_5\ \longrightarrow\ T\times\Z/10\Z,\qquad
 (y,h)\longmapsto (y^{-1},h(0)).
\]
Left multiplication by $(z^{-1},1)$ gives the indicated shift.
Left multiplication by $(1,h)$ relabels the tree and applies $h$
on every decagon. Both preserve adjacency. As the graph is
connected, the neighbors of the identity give a symmetric
generating set, of size three.
\end{proof}

This group is virtually free. The even words of $T$ form a free
subgroup of index two, with basis $t_it_0$ for $i\ne0$. For
example, inversion on this basis defines an involutory
automorphism of the abstract free group. In its semidirect
product by the involution $t_0$, each basis element times $t_0$
is an involution, giving the inverse isomorphism to $T$.

\subsection{A certificate in one decagon}
For a nonempty set $M$ of occupied positions let $m=|M|$, let
$e$ count its induced cycle edges and let $f$ count the full
ports $P_i\subseteq M$.

\begin{lemma}\label{lem:portPrice}
Whenever $f>0$,
\[
 22e+2f+40\le27m .
\]
\end{lemma}
\begin{proof}
Rotate a full port to $P_0=\{0,3\}$. Assign weight $22$ to
each cycle edge and $2$ to each port pair. For edge $(j,j+1)$
give position $j$ the share $a_j$ in the table, and the other
end the rest. The row $b_j$ splits the port weights, with
$b_{2i}+b_{2i+3}=2$.
\[
\begin{array}{c|rrrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8&9\\ \hline
 a_j&6&11&16&0&4&7&11&15&18&22\\
 b_j&1&0&0&1&1&2&1&1&2&1\\ \hline
 a_j+22-a_{j-1}+b_j&7&27&27&7&27&27&27&27&27&27
\end{array}
\]
The sum received by $M$ is $27m-40$, since $0,3\in M$.
It includes the entire weight of all internal edges and full
ports, proving the claim.
\end{proof}

\goodbreak
\begin{proposition}\label{prop:decagonFinite}
The finite mean-degree supremum is $27/11$.
\end{proposition}
\begin{proof}
Root the tree. For a finite set $K$, consider its nonempty
pieces $M$ in the decagons. Let $x$ count the occupied matches
to the parent, meaning external edges with both endpoints in
$K$. At the root take $x=0$. Let $j$ count incident tree edges
with both matches occupied, including the parent edge when
$x=2$. We claim
\begin{equation}\label{eq:virtPrice}
 22(e+x)+2j\le27m+4\ind_{\{x=2\}}.
\end{equation}
For $x=2$ this follows from Lemma~\ref{lem:portPrice} and
$j\le f$. For $x\le1$ and $m<10$ use $e\le m-1$ and $2j\le m$.
For $x\le1$ and $m=10$ use $e=10$ and $j\le5$.
Summing \eqref{eq:virtPrice}, each doubly occupied tree edge
contributes twice to $\sum j$ and once to
$\sum\ind_{\{x=2\}}$. Thus $22|E(X[K])|\le27|K|$.

For the reverse bound, take all decagons over a tree ball of
size $N$. At each adjacent exterior tree vertex take the
four-position path between the positions in its incoming port,
as in Figure~\ref{fig:decagons}. There are
$5N-2(N-1)=3N+2$ such leaves. Each contributes four vertices
and five edges including its incoming matches. In total there
are $22N+8$ vertices and $10N+2(N-1)+5(3N+2)=27N+8$ edges.
Let the ball grow.
\end{proof}

\begin{proposition}\label{prop:decagonInvariant}
For any Cayley presentation containing the shifts in
Lemma~\ref{lem:decagonModel}, the supremum $b$ and its
restriction to periodic partitions both equal $12/5$.
\end{proposition}
\begin{proof}
With the same rooted count on any finite cell we have
\[
 e+x\le m+\lfloor m/4\rfloor.
\]
For $4\le m<10$ use $e\le m-1$, $x\le2$. For $m=10$ the
right side is $12$. For $m\le3$ the only case to check is
$x=2$, when a full port is present and the endpoints at
distance three cannot lie on a path of at most three positions
within the piece. Hence $e\le m-2$, also a consequence of
Lemma~\ref{lem:portPrice}.

Pay each vertex of such a piece
$2(m+\lfloor m/4\rfloor)/m$. On every finite cell the sum of
payments dominates the sum of internal degrees. On a decagon,
the piece sizes sum to ten, so the total payment is at most
$2(10+\lfloor10/4\rfloor)=24$.

To pass to expectations, let each vertex distribute its
payment uniformly over its cell, and do the same with its
internal degree. For either transport the expected sum received
by the decagon over $1$ equals its expected sum sent. Indeed,
the expected transport from fiber $y$ to fiber $1$ equals that
from $1$ to $y^{-1}$ by translation, and we may sum nonnegative
terms. At each receiving vertex the cell inequality compares
these two transports. The expected degree is the same at all
positions by full invariance. Consequently it is at most
$24/10$.

For a periodic construction take the lines of the tree using
only directions $0,1$. At the root choose uniformly a direction
in $\{0,1\}$ called the predecessor, and independently a phase
in $\Z/n\Z$. Across a step of type $0$ or $1$ flip the indicated
direction, subtracting one from the phase if the step is to the
predecessor and adding one otherwise. Leave both values
unchanged on every other type of step. Each rule is an
involution, so these states on the tree are permuted as a
finite family under its right shifts. On each line the
predecessor specifies a consistent orientation, with phase
decreasing toward the predecessor.

Cut the edge to the predecessor at every vertex of phase zero,
using no tree edges outside the lines. Take whole decagons over
each resulting segment of $n$ vertices as a cell. Each segment
has $10n$ positions and $10n+2(n-1)$ internal edges. Uniform
phase, or the same transport calculation, gives mean degree
\[
 2+\frac25(1-1/n).
\]
To get full invariance, average the law over representatives
of the left cosets of the shift subgroup. The choice of
representatives has no effect by shift invariance, and left
translations permute these cosets. On pulling the root back
by the representatives, one obtains a representative of each
shift orbit, hence one of each position. The mean over positions
is therefore the expected root degree. Let $n$ tend to infinity.
\end{proof}

\subsection{The answer and minimality}
\begin{proof}[Proof of the main theorem]
Lemma~\ref{lem:decagonModel} gives the cubic Cayley graph.
Propositions~\ref{prop:decagonFinite} and
\ref{prop:decagonInvariant} give $a=27/11$ and $b=12/5$.
Equation~\eqref{eq:isoperimetry} gives $\iota_E=6/11$.
Proposition~\ref{prop:nonattainment} excludes finite-cluster
laws at $b$, and the periodic laws above approach $b$.
\end{proof}

\begin{proposition}\label{prop:lowDegree}
If $d\le2$ then $a=b=d$.
\end{proposition}
\begin{proof}
A finite graph permits the whole vertex set. In an infinite
connected graph arbitrarily large finite connected sets have
mean degree at least $2-2/|K|$. Hence $d=2$ and $a=2$.
Use the priority partition of Section~\ref{sec:priority} for a finite $K$ with boundary
ratio tending to zero. At adjacent vertices $1,s$ the sets of
covering indices are $K^{-1}$ and $sK^{-1}$. Both have size
$|K|$ and their intersection has size at least
$|K|-|\partial_E K|$, by counting $v\in K$ with $vs\in K$.
Their minimum priorities agree with probability equal to
intersection size divided by union size, which tends to one.
Opening within the classes gives $b=d$. Equivalently,
apply the lower bound of Theorem~\ref{thm:universal} below at
$a=d$, using Lemma~\ref{lem:completion} for bonds.
\end{proof}

\section{The degree at a prescribed percolation probability}\label{sec:interval}

\subsection{The strict upper endpoint}
Let $\omega$ be an invariant bond law of expected degree $z$.
Mark all vertices in infinite clusters. A mark has probability
$\theta$ at every vertex. The event of having any marks is a
countable union of the single-vertex events, proving
\eqref{thm:zeroProfile}. Suppose $\theta<1$.

Form a partition into the finite clusters of $\omega$ and the
singletons at marks. Call its cells pieces. We shall enlarge the
pieces while keeping at most one mark per piece. For such a
partition count all edges within pieces and, in addition, all
open edges of $\omega$ between marks. The edge sets are
disjoint. Initially the expected degree of their union is at
least $z$.

There is a generator $s$ such that with positive probability
$o$ is unmarked and $s$ is outside its piece. Indeed, whenever
there is a finite cluster it has a boundary edge. Apply
countability and translate its inner endpoint to the root.
Fix a finite set $K$ which, with positive probability on this
event, is the union of the two pieces. Use the independent
translate partition of Section~\ref{sec:priority} for $K$.
Merge the pieces in each translate cell that is a union of
whole pieces and contains at most one mark. These decisions
are measurable and translation equivariant. As in
Proposition~\ref{prop:nonattainment}, with positive probability
$K$ itself is a translate cell and the specified union occurs.
This adds the edge from $o$ to $s$, without losing any counted
edge. The new expected degree $z'$ therefore satisfies $z'>z$.

Independently take an invariant partition $\C$ into finite
cells with $\E D_{\C}(o)=s_0$. Keep all edges within the
enlarged pieces. Keep an open edge between marks only when
both ends belong to the same cell of $\C$. This gives finite
clusters. Indeed, passage between pieces is possible only at
marks, and a piece has at most one mark. All marks visited
along a path therefore lie in a single finite cell of $\C$,
and each carries just one finite piece. The loss at the root
is at most $\ind_{\{o\text{ marked}\}}(d-D_{\C}(o))$. Hence
\[
 z'-\theta(d-s_0)\le b .
\]
By Lemma~\ref{lem:completion} we may let $s_0$ tend to $b$
while keeping $z'$ fixed. It follows that
$z<z'\le (1-\theta)b+\theta d$. For $\theta=1$ the upper
bound $d$ is attained by the fully open graph.

\subsection{The lower endpoint}
For the lower bound of \cite[Theorem~6.1]{BLPS} we use the
argument in the hint to Exercise~8.49 of \cite{LP}. Flag the
vertices independently of each other and of the bonds with probability
$p\in(0,1)$. Almost surely every infinite cluster contains
a flag, by conditioning on the bonds and using countability.
Each unflagged vertex in a cluster with a flag points along
an open edge that decreases its distance to the nearest flag.
Use a fixed order of the generators to break ties. No edge
gets opposite arrows. By \eqref{eq:transport}, the mean
indegree equals the mean outdegree. Thus the mean degree of
the undirected arrow graph is at least $2(1-p)\theta$ and
at most $z$. Let $p$ decrease to zero.

For attainment, apply the arrow rule to the fully open graph
and take a subsequential weak limit of the arrow laws as
$p\downarrow0$. Such a limit exists on the compact metrizable
product of the finite sets of choices at the vertices.
Invariance passes to the limit. Degree depends on finitely
many coordinates, so the mean undirected degree tends to
$2$. Every finite nonempty set with no outgoing arrow must
contain a flag, since otherwise an arrow could always
decrease the distance within the set. For a fixed such
candidate $K$ the event of no outgoing arrow is clopen and
has probability at most $p|K|$. In the limit it has
probability zero. Taking a countable union excludes every
finite component.

\subsection{Realizing intermediate values}
\begin{proof}[Proof of Theorem~\ref{thm:rootInterval}]
Mix this last law with the empty graph, with respective weights
$\theta$ and $1-\theta$. This attains $2\theta$. With the
same weights, mix the fully open graph with finite-cluster
laws approaching $b$. This approaches the right endpoint of
\eqref{thm:infiniteProfile}. Mixing any laws at fixed $\theta$
preserves $\theta$ and interpolates their means. The endpoint
bounds give the stated interval.
\end{proof}

\subsection{Which vertices enter the mean?}
The expected degree in the question includes isolated
vertices. This convention matters. To see why, consider the
conditional expectation given that $\deg_\omega(o)>0$,
assuming the conditioning event has positive probability.
For finite clusters this conditional mean is at most $a$
by applying the transport in Section~\ref{sec:general} only
on nonsingleton clusters, as in \cite[Exercise~8.9]{LP}.

It can exceed $b$. Take the finite set $K$ in the proof of
Proposition~\ref{prop:decagonFinite} with $N=6$, a tree ball
of radius one before adding the leaf pieces. It has $140$
vertices and $170$ induced edges, with no isolated vertices.
Give each translate $gK$ an independent uniform priority in $[0,1]$
indexed by its center $g$, and retain it when this priority
is strictly least among all centers in $gKK^{-1}$. Retained
translates are disjoint. Open their internal edges and no
others. The law is invariant, and the root belongs to a
retained translate with positive probability. Given that it
does, its position there is uniform on $K$, since each
candidate center wins with the same probability and these
events are disjoint. Its conditional mean degree is therefore
$17/7>12/5$. Every cluster is finite.

In particular, when comparing with the conditional expression
in \cite[Theorem~8.13(i)]{AL}, one cannot replace the root
event there by positive open degree while retaining the
constant $\alpha(\mu)=b$. Even a positive excess over $b$
under this conditioning need not give any infinite component.

\section{A comparison by shared priorities}\label{sec:universal}

Recall the sets $A_v$ of candidate centers from
Section~\ref{sec:cubic} and the function $\f(x)=x/(2-x)$.

\begin{proposition}\label{prop:translateBound}
For every finite mean degree $t=2e(K)/|K|$ there is an invariant
random partition into finite cells with expected internal degree
at least $dt/(2d-t)$.
\end{proposition}
\begin{proof}
Put $\rho_s=|A_o\cap A_s|/N$ for $s\in S$. Inversion identifies
$A_o\cap A_s$ with the set of $x\in K$ such that $xs\in K$.
Consequently $\sum_s\rho_s=t$. The minimum among the priorities
on $A_o\cup A_s$ is attained at a uniform element almost surely.
The edge from $o$ to $s$ stays inside a cell with probability
\[
 \frac{|A_o\cap A_s|}{|A_o\cup A_s|}
   =\frac{\rho_s}{2-\rho_s}=\f(\rho_s).
\]
Convexity gives $\sum_s\f(\rho_s)\ge d\f(t/d)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:universal}]
A single edge gives $a>0$ and the degree bound gives $a\le d$.
Pass to the supremum in Proposition~\ref{prop:translateBound}.
As $\f(x)>x/2$ for $0<x\le1$, we obtain $b>a/2$.
The remaining assertion follows from
\[
 (\gap)-x+\f(x)=\frac{(x-2+\sqrt2)^2}{2-x}
 \qquad(0\le x\le1).\qedhere
\]
\end{proof}

\section{The strict comparison}\label{sec:strict}

\subsection{A gain from isolated vertices}

\begin{proposition}\label{prop:isolatedBound}
Given $t=2e(K)/|K|$ and $u\ge0$, an invariant random partition
into finite cells achieves expected internal degree at least
\[
 d\f(t/d)+\frac{e^{-u}}4\left(1-d e^{-u(1-t/d)}\right).
\]
\end{proposition}
\begin{proof}
Sample as in Proposition~\ref{prop:translateBound}.
Call a vertex isolated if its label differs from all its
neighbors' labels. The event that every priority in $A_o$ is
at least $1-e^{-u/N}$ has probability $e^{-u}$.
For each $s$ the corresponding event on $A_o\cup A_s$ has
probability $e^{-u(2-\rho_s)}$. If the root event occurs and
none of the union events does, every neighbor has a strictly
better minimum than the root. Hence the probability of isolation
is at least
\[
 e^{-u}\left(1-\sum_{s\in S} e^{-u(1-\rho_s)}\right).
\]

Fix $s_0\in S$ and toss independent fair coins at all vertices,
independently of the priorities. At each isolated vertex $v$
showing heads, replace its label by the \emph{original} label
of $vs_0$. All other vertices keep their labels. The resulting
partition is invariant, and each label class lies in the union
of its original class and the right translate of that class by
$s_0^{-1}$. Neither endpoint of an internal edge switches labels.
An isolated root showing heads gains at least one neighbor when
$s_0$ shows tails. The expected gain is therefore at least a
quarter of the isolation probability.

It remains to average the directional estimates. For $0\le z\le1$,
the function
\[
 z\longmapsto \f(z)-\tfrac14 e^{-u}e^{-u(1-z)}
\]
is convex. Indeed $\f''(z)=4/(2-z)^3\ge1/2$ and
$u^2e^{-u}\le1$ since $e^{u/2}\ge(1+u/4)^2\ge u$.
Jensen's inequality applied to the $\rho_s$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strictBound}]
Choose $u=\log(2d)/(1-a/d)$, which is finite by nonamenability.
For every finite mean $t\le a$,
$d e^{-u(1-t/d)}\le1/2$. The gain in Proposition~\ref{prop:isolatedBound}
is thus at least $e^{-u}/8$ with the same $u$ for every $K$.
Letting $t$ approach $a$ gives the bound. The square identity
in the proof of Theorem~\ref{thm:universal} gives strictness of
the discrepancy estimate.
\end{proof}

\section{Growing the cells after stopping the priorities}\label{sec:growth}

\subsection{Assigning vertices in stages}
Suppose that some vertices have been assigned to finite cells,
leaving the rest unassigned, and that the whole construction
is invariant. Count unassigned vertices as singletons and let
$q$ be their probability at the root. If almost surely at least
one vertex is assigned, we claim
\[
                    b\ge \E D_{\C}(o)+2q .
\]
Cycle through the generators in a fixed order. At a step for
$s$, each unassigned $v$ for which $vs$ is assigned joins the
cell of $vs$, using the assignments at the start of the step.
Every cell stays finite at every finite stage. No old internal
edge is lost. Each joining vertex contributes a distinct new
edge. If the probability of joining at the root is $p$, the
mean degree increases by at least $2p$ by \eqref{eq:transport},
while $q$ decreases by $p$. Every vertex eventually joins by
induction on its distance from the initially assigned set.
Thus $q$ tends to zero. The assertion follows by bounding
the mean degree at each finite stage by $b$.

\subsection{Stopping early}
Use the priorities for $K$ of size $N$ and mean degree $t$
from Proposition~\ref{prop:translateBound}. For $u>0$
assign only vertices whose minimum priority is less than
$1-e^{-u/N}$. There is almost surely an assignment since the
group is infinite. A given vertex remains unassigned with
probability $e^{-u}$. With the overlap $\rho_s$ from that
proposition, the chance of a common assigned label at $o,s$ is
\[
 \frac{\rho_s}{2-\rho_s}
   \left(1-e^{-(2-\rho_s)u}\right)
   =\int_0^u \rho_s e^{-(2-\rho_s)v}\,dv .
\]
Indeed, the location of the minimum on the union is uniform
and independent of its value. The integrand is convex in
$\rho_s\in[0,1]$. Summing and using Jensen's inequality gives
\[
 \E D_{\C}(o)+2q\ \ge\
 \frac{dt}{2d-t}\left(1-e^{-(2-t/d)u}\right)+2e^{-u}.
\]

\subsection{Packing finite sets in the unassigned part}
Let $F$ be any nonempty finite set of mean degree $r$.
We prove the stronger bound
\begin{equation}\label{thm:bonusBound}
 b\ge L(u)+\max\{0,r-2\}\frac{|F|e^{-u|F|}}{|FF^{-1}|}.
\end{equation}
If $r>2$, take a fresh independent field of uniform
priorities in $[0,1]$, one per center. Insert $gF$ as an assigned cell
if all its vertices are unassigned and its center has strictly
least priority among centers of translates meeting it. These
cells are disjoint. For a given center the priority test
succeeds with probability $1/|FF^{-1}|$ since the competitors,
including itself, are indexed by $gFF^{-1}$. Independently,
the probability of being wholly unassigned is at least
$e^{-u|F|}$ since at most $N|F|$ early priorities are tested.
There are $|F|$ candidate centers covering $o$, with disjoint
success events. Distributing the new internal degrees equally
over the inserted cells as in \eqref{eq:transport}, the gain in
$\E D_{\C}(o)+2q$ is $r-2$ times the probability of insertion
at the root. For $r\le2$ omit the insertion. Apply the growth
argument and let $t$ tend to $a$ with $F$ fixed. Continuity
as $u\downarrow0$ includes $u=0$.

\begin{proof}[Proof of Theorem~\ref{thm:optimizedBound}]
For $a>2$ some $F$ has $r>2$, giving strictness in
\eqref{thm:partialPriority}. On every infinite graph here
$a\ge2$ by taking large finite connected sets. For $a<d$,
\[
              L'(u)=e^{-u}(a e^{-\beta u}-2).
\]
The maximum occurs at $u=\log(a/2)/\beta$ and substitution
gives the stated value. It is at least $L(0)=2$.
If $a=2$, the upper bound $b\le a$ gives equality.
\end{proof}

\section{Products and gaps at every degree}\label{sec:products}

The formula for $a$ in \eqref{thm:productThresholds} is the
edge-isoperimetric product rule in \cite[Section~4.1]{Blanchi}
written using \eqref{eq:isoperimetry}. We include its proof to
explain why the same argument works for $b$.

\begin{proof}[Proof of Theorem~\ref{thm:addThresholds}]
The Cartesian product is the Cayley graph of the direct
product with each generating set embedded in its own factor.
Degrees add. Slicing a finite vertex set along the first
factor bounds its mean degree in that direction by the
first finite-set supremum, since the mean is a weighted
average over nonempty slices. Slice along the other factor
for the remaining edges. Products of finite sets approaching
the respective suprema give the reverse bound.

For an invariant finite-cell partition, intersect its cells
with the layer through the identity in each direction. Each
restriction is an invariant finite-cell partition of its
factor. Hence the expected internal root degree is at most
the sum of the thresholds. Conversely, take independent
invariant finite-cell partitions on the factors and use all
products of their cells. The expected internal degrees add.
Lemma~\ref{lem:completion} gives the assertion for bonds.

A clique of order $k+1$ is a Cayley graph of a cyclic group
with both suprema equal to $k$. For $d>3$ take the product
of the cubic example with a clique of order $d-2$. This
gives \eqref{thm:everyDegreeGap}, and $a<d$ verifies
nonamenability. For $d=3$ use the example itself.
\end{proof}

\section{An exact gap on a tree of fibers}\label{sec:tree}

Let $H$ be a group of order $h=k+1$ with $k\ge2$.
Let $B$ be the free product of involutions $t_i$, $i\in H$,
with tree edges $x\sim t_i x$. Replace each tree vertex $x$ by
a fiber $\{x\}\times H$. Across an edge labeled $i$, join the
two copies of $H\setminus\{i\}$ by a complete bipartite graph.
These subsets of the fibers are the \emph{ports} of the edge.
There are no other edges. Write $X_H$ for this graph.

A Cayley presentation of $X_H$ is called compatible here if its
left translations include all maps $(x,j)\mapsto(xz,j)$,
$z\in B$.

\begin{theorem}\label{thm:strictGap}
The graph $X_H$ admits a compatible Cayley presentation of degree
$k^2$, with
\[
 b=2k\left(1-\frac{2}{(k+1)^2}\right)
 < a=\frac{2k^3}{k^2+1}< k^2.
\]
The supremum $b$ is unchanged if one restricts to periodic
partitions, and no invariant random partition into finite cells
attains it.
\end{theorem}

\begin{lemma}\label{lem:cayleyModel}
The construction gives a compatible Cayley graph of degree $k^2$.
\end{lemma}
\begin{proof}
Let $H$ act on $B$ by permuting subscripts by left multiplication.
The group $B\rtimes H$ acts regularly by identifying $(y,j)$
with the vertex $(y^{-1},j)$. Its left translations are generated
by the right translations of $B$ and simultaneous relabelings of
subscripts and fiber vertices, all graph automorphisms.
To see connectedness directly, any two positions in the same
fiber can cross a port omitting a third position and return
through it. Thus we can traverse any tree path, choosing a
suitable position before each step.

The group is $H*C_2$ with $t=t_1$ generating $C_2$. Indeed, the
identifications $t_i=i t i^{-1}$ and $t=t_1$ give inverse
homomorphisms by the defining relations.

The neighbors of the identity have group coordinates
$(t_i,j)$ with $i\ne1$ and $j\ne i$. Equivalently they are
$u^{-1}tv$ with $u,v\in H\setminus\{1\}$, by taking $i=u^{-1}$
and $j=u^{-1}v$. These $k^2$ elements form a symmetric generating
set. Products using the same $u$ give all $v^{-1}w$ for
$v,w\ne1$. For any $g\in H$ we may take $v\notin\{1,g^{-1}\}$
and $w=vg$. We thus obtain $H$ and then $t$.
\end{proof}

\subsection{Charging edges to pieces}
For a finite nonempty vertex set $K$, root the underlying tree at
the identity of $B$. A \emph{piece} is the nonempty intersection
of $K$ with a fiber. For each such piece record
\begin{itemize}
\item its size $m$,
\item its occupancy $c$ of the port toward the parent, and the
parent's occupancy $x$ of the opposite port, with $c=x=0$ at
the root and $x=0$ if the parent fiber is empty,
\item the number $f$ of occupied child fibers toward which this
piece contains the full port.
\end{itemize}
Count a child even when its own port is empty. Then
$e(K)=\sum xc$ and $\sum f=\sum\ind_{\{x=k\}}$.
For $0\le u<1$ put
\[
 \B_u(m)=
 \begin{cases}
 km-u,&1\le m\le k,\\
 k^2+(k-1)u,&m=k+1.
 \end{cases}
\]

\begin{lemma}\label{lem:piece}
Every piece satisfies
\[
 xc+uf-u\ind_{\{x=k\}}\le\B_u(m),
\]
strictly when $x=0$.
\end{lemma}
\begin{proof}
If $m\le k$, at most one port can be full. Thus $f\le1$,
and $f=0$ if $c=m$, since any full port in that case faces the
parent. For $c=m$ the inequality follows by subtraction if $x=k$,
and otherwise $xc\le km-m<km-u$.
For $c<m$ we have $xc+uf\le k(m-1)+u<km-u$.

For a full nonroot piece, $c=k$ and $f\le k$.
At $x=k$ the left side is at most $k^2+ku-u$.
Otherwise $xc+uf\le k(k-1)+ku<k^2+(k-1)u$.
At a full root the left side is at most $(k+1)u$, strictly below
the budget as $2u<k^2$.
\end{proof}

Summing over occupied fibers cancels the terms involving $u$ on
the left. A piece of least depth has $x=0$, so
\begin{equation}\label{eq:projected}
 e(K)<\sum_{\text{pieces of }K}\B_u(m).
\end{equation}
This strict inequality has no dependence on the chosen root.

\begin{proposition}\label{prop:finiteThreshold}
The finite-set threshold of $X_H$ is $2k^3/(k^2+1)$.
\end{proposition}
\begin{proof}
Take $u=k^2/(k^2+1)$ and $A=k^3/(k^2+1)$. Then
\begin{equation}\label{eq:singleBudget}
 \B_u(m)\le Am \qquad(1\le m\le k+1).
\end{equation}
For a proper piece this says $(k-A)m\le u$, equivalent to $m\le k$.
For $m=k+1$ it holds with equality. Thus $a\le2A$.

In a ball of radius $R\ge1$ in the tree, take the whole fiber at
every interior vertex and just the port toward the parent at every
leaf. With $n$ interior vertices the tree has $(k-1)n+2$ leaves
and $kn+1$ edges by degree counting. Each such edge contributes
$k^2$ edges to the set, which has $(k^2+1)n+2k$ vertices.
Since $n\to\infty$ with $R$ and
\begin{equation}\label{eq:singleBall}
 \lim_{n\to\infty}\frac{k^2(kn+1)}{(k^2+1)n+2k}=A ,
\end{equation}
we get $a\ge2A$.
\end{proof}

\subsection{Packing all the pieces of a fiber}
Set $u=k/(k+1)$ and $P=k(k+1)-2k/(k+1)$.
If a fiber is partitioned into nonempty pieces of sizes $m_j$,
\begin{equation}\label{eq:partition}
 \sum_j\B_u(m_j)\le P.
\end{equation}
A single piece gives $k^2+(k-1)u=P$. For $l\ge2$ pieces the
sum is $k(k+1)-lu\le P$.

\begin{proposition}\label{prop:invariantUpper}
For every compatible presentation and every invariant random
partition into finite cells, $\E D_{\C}(o)<2P/h$.
\end{proposition}
\begin{proof}
At $v=(x,j)$ let $m_v=|\C(v)\cap(\{x\}\times H)|$ and set
$W(v)=\B_u(m_v)/m_v$. For a bounded nonnegative vertex weight $Z$
equivariant under the right translations of $B$, the fiber form
of mass transport gives
\[
 \sum_{j\in H}\E Z(1,j)
 =
 \sum_{j\in H}\E\left[\frac{1}{|\C(1,j)|}
                   \sum_{w\in\C(1,j)} Z(w)\right].
\]
Indeed let each vertex distribute its weight uniformly to its
cell. Sum the expected transfers between ordered pairs of fibers,
then use \eqref{eq:transport} for the right action, where the
same inversion argument applies. This formula requires no
symmetry of the weights under permutations of a fiber.

Use first $Z=D_{\C}/2$, then $Z=W$. For each cell, the sum
of the first weight is strictly smaller than the sum of the
second by \eqref{eq:projected}. The left sides therefore satisfy
the same strict inequality. By transitivity the first left side
is $h\E D_{\C}(o)/2$. By \eqref{eq:partition} the second is at most $P$.
\end{proof}

\subsection{Periodic laws approaching the upper bound}
A periodic partition gives an invariant law on the finite list
by counting measure divided by its size. In particular
\begin{equation}\label{eq:periodicInvariant}
 \{\text{periodic means}\}\ \subseteq\
 \{\text{invariant finite-cell means}\}.
\end{equation}

\begin{proposition}\label{prop:periodicConstruction}
For every compatible presentation and every positive integer $n$,
a periodic partition has expected internal degree at least
\[
 \frac{2P}{h}-\frac{4k^2}{h^2 n}.
\]
\end{proposition}

\begin{proof}
Fix $p\in H\setminus\{1\}$. We construct a periodic state on the
tree so that each vertex has two neighbors of colors $1,p$,
one of each. Call the vertices of these two colors active.
They induce double rays, which a cyclic phase will cut into finite
segments.

Start with a uniform state
$(y,\epsilon,r)\in H\times\{+,-\}\times\Z/n\Z$
at the root, representing color, sign and phase. Across an edge
of label $i$ reverse the sign and change the color to $iy$ at
sign $+$ or to $i^{-1}y$ at sign $-$. Subtract one from the phase
in either of the cases
\[
 (\epsilon=+,\ i=1),\qquad(\epsilon=-,\ i\ne1).
\]
Add one in the remaining cases. Each transition is an involution,
so the rules define an action of $B$ on the finite set of states.
At a vertex $x$ use the image of the initial state by $x$.
Right translation $x\mapsto xz$ is compensated by applying
$z^{-1}$ to the initial state. This gives a list permuted by
the right translations.

Each color occurs once among the neighbors of every tree vertex.
Of the two active neighbors of an active vertex, exactly one
uses the subtracting rule. Orient toward that neighbor. Across
an active edge the rules are opposite, so each double ray has
a consistent orientation, including for $n=1,2$.
Cut the outgoing edge whenever the phase is zero. Each resulting
segment has $n$ vertices. Put all fibers of a segment into one
cell. At an inactive vertex send the port toward its color-$1$
neighbor to that neighbor's cell. The remaining vertex lies in
the port toward color $p$, since the omitted labels are distinct.
Send it to the cell of the color-$p$ neighbor. Each cell is finite.

To make the law invariant under all left translations, let $L$
be the subgroup acting by right translations of $B$. Its orbits
are indexed by $H$. Take representatives of $L\backslash\G$
that carry $o$ to $(1,j)$, $j\in H$, and pull back the list by
a uniform representative. This works for every compatible
presentation. Right multiplication permutes the cosets, and any
resulting change of representative on the left by an element
of $L$ permutes the list. In particular the new root mean is the
mean over the original states and all vertices of the root fiber.

Charge the $k^2$ internal edges of each retained active edge to
its tail. An inactive fiber contributes $k^2+k$ edges through its
attachments. No edge is counted twice. By invariance under the
right translations, the expected incoming count equals the expected
outgoing count per fiber. The active fraction is $2/h$, and the
phase is uniform independently of color. Therefore the expected
internal degree is at least
\begin{equation}\label{eq:cuts}
 \frac2h\left(\frac2h k^2(1-1/n)+
       \left(1-\frac2h\right)k(k+1)\right)
 =\frac{2P}h-\frac{4k^2}{h^2 n}.
 \qedhere
\end{equation}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strictGap} and \eqref{thm:degreeFour}]
Propositions~\ref{prop:invariantUpper} and~\ref{prop:periodicConstruction}
give $b=2P/h$ and nonattainment. The finite calculation gives
\begin{equation}\label{eq:separation}
 a-b=\frac{2k(k-1)^2}{(k+1)^2(k^2+1)}>0,
 \qquad a< k^2 ,
\end{equation}
where the last inequality follows from $k^2+1-2k=(k-1)^2>0$.
For $k=2$ we obtain \eqref{thm:degreeFour} by substitution.
\end{proof}

\section{Selections and a sharp factor}\label{sec:flags}

To make $b/a$ approach $1/2$, we arrange many different
dense finite sets through each vertex. Choices made by distinct cells must compete
for space in the same fiber.

\subsection{A finite selection inequality}
Let $Q$ be a set of size $q$ and $J\subseteq Q$ have size $r\ge1$.
Write $\Sym_Q$ for the permutations of $Q$ and $h=q!$.
Each $\sigma\in\Sym_Q$ selects the set $A_\sigma=\sigma J$.
A \emph{selector} is a function $f$ with $f(\sigma)\in A_\sigma$.
It may depend on the whole permutation. For independent uniform
$\sigma,\tau$ put $L=|A_\sigma\cap A_\tau|$.

\begin{lemma}\label{lem:selector}
For any selectors $f,g$,
\[
 \PP\{f(\sigma)=g(\tau)\}\le \E\frac{L}{2r-L}.
\]
\end{lemma}
\begin{proof}
Use the greedy assignment argument of
Angel and Spinka \cite[Lemma 15]{AS}. See also
\cite[Lemma 2.2]{Bavarian} for independent random subsets.
Let $F_i=|\{\sigma:f(\sigma)=i\}|$.
Order the labels by nonincreasing $F_i$, resolving ties arbitrarily.
Reassign each permutation to the first eligible label in this
order and let $G_i$ be the resulting loads. Then
\[
 \sum_i F_i^2\le\sum_i F_iG_i
      \le\tfrac12\sum_i(F_i^2+G_i^2).
\]
The first inequality holds because each reassignment maximizes
the initial load among eligible labels. Hence $\sum F_i^2\le\sum G_i^2$.
The quantity $\sum G_i^2/h^2$ is the probability that the first
eligible labels coincide. By symmetry it is unchanged on averaging
over uniform orders. Conditional on $A_\sigma,A_\tau$, a common
first label occurs exactly when the first element of their union
lies in the intersection. This proves the bound for $g=f$. The
general case follows by bounding the inner product of the load
vectors by the mean of their squared norms.
\end{proof}

For $r\ge2$ we use
\begin{equation}\label{eq:moments}
 \E L=\frac{r^2}q,\qquad
 \E[L(L-1)]=\frac{r^2(r-1)^2}{q(q-1)},\qquad
 \operatorname{Var}L\le r .
\end{equation}
Count individual labels and ordered pairs of distinct labels.
The variance bound follows from
$\E[L(L-1)]\le(\E L)^2$.

\subsection{A free product on the labels}
Let $M$ be a group of order $m\ge2$, let $2\le r\le q$ and put
$F=*_{i\in Q} M_i$ with each $M_i$ a copy of $M$.
Write $u_i(c)$ for $c$ in copy $i$.
Over each $x\in F$ place a fiber of flags $(x,\sigma)$,
$\sigma\in\Sym_Q$. Join
\[
 (x,\sigma)\quad\text{to}\quad (u_i(c)x,\tau)
 \quad\text{if}\quad c\ne1,\quad i\in A_\sigma\cap A_\tau.
\]
Let $T=hr/q$ be the number of permutations selecting any fixed
label.

\begin{theorem}\label{thm:flagFamily}
This is a Cayley graph of degree $d=r(m-1)T$ with
\begin{align*}
 \frac1r&\le\frac ad\le\frac{m+1}{r(m-1)},\\
 \frac1{2r-1}&\le\frac bd\le
 \frac1{2r-1}+\frac{(r-1)^2}{r(2r-1)(q-1)}+\frac2{r(m-1)}.
\end{align*}
\end{theorem}

\begin{proof}
The semidirect product $F\rtimes\Sym_Q$ permutes the factors by
the indicated action on $Q$. As before, invert the first coordinate
to identify group elements with vertices. Simultaneous relabeling
and right translation on $F$ preserve the graph. Flags in the same
fiber whose chosen sets overlap can be connected by a step along
their common label and a return along that label. Any two chosen
sets can be linked by an intermediate set meeting both since
$r\ge2$. This allows every step in $F$, proving connectivity.
All indicated steps in the first coordinate are distinct, giving
the stated degree.

Fix $i$. Take all flags selecting $i$ in the $m$ fibers of
the factor $M_i$. Each vertex has at least $(m-1)T$ neighbors
in the set, proving $a\ge d/r$. Theorem~\ref{thm:universal}
gives $b\ge d/(2r-1)$.

For the upper bounds write $C_x=\{\sigma:(x,\sigma)\in K\}$
for a finite set $K$. For a piece $C\subseteq\Sym_Q$ put
\[
 c_i(C)=|\{\sigma\in C:i\in A_\sigma\}|,\qquad
 z(C)=\max_i c_i(C).
\]
We claim
\begin{equation}\label{eq:flagBudget}
 2e(K)\le\sum_x\left((m-1)z(C_x)^2+2T|C_x|\right).
\end{equation}
At a nonidentity $x$ mark the index of the first syllable in
its reduced word. For fixed $i$ and $y=u_i(c)x$, $c\ne1$, at
least one of $x,y$ has mark $i$. If both do, the contribution
$c_i(C_x)c_i(C_y)$ of this pair of fibers to $e(K)$ is at most
$\tfrac12(z(C_x)^2+z(C_y)^2)$. Otherwise charge the whole
contribution to the marked end, say $x$, at most $T|C_x|$.
At a given $x$, only one index is marked. Along it at most one
of the $m-1$ steps cancels the first syllable. Summing these
charges and doubling proves \eqref{eq:flagBudget}. Since
$z(C)^2\le T|C|$, we obtain $a\le(m+1)T$.

To apply \eqref{eq:flagBudget} to a partition into finite cells,
write $P(C)$ for the expression in parentheses there. Give each
vertex in the piece $C$ the weight $P(C)/|C|$. These weights
are bounded and equivariant under right translations on $F$.
As in Proposition~\ref{prop:invariantUpper}, mass transport
compares internal degrees and weights by first summing on cells,
then over the root fiber. Thus it suffices to bound
\[
 \frac1h\sum_{C\in\mathcal P} P(C)
\]
for every partition $\mathcal P$ of $\Sym_Q$ into pieces.
For each piece choose $i$ maximizing $c_i(C)$. Assign every
eligible flag in the piece to $i$, the rest to arbitrary eligible
labels. If $F_i$ are the resulting loads,
\[
 \sum_{C\in\mathcal P}z(C)^2
   \le \sum_i F_i^2
   \le h^2\E\frac{L}{2r-L},
\]
by Lemma~\ref{lem:selector}. Dividing by $d$ gives
\[
 \frac bd\le\frac q{r^2}\E\frac{L}{2r-L}+\frac2{r(m-1)}.
\]
For integers $0\le l\le r$,
\[
 \frac l{2r-l}=\frac l{2r-1}
   +\frac{l(l-1)}{(2r-1)(2r-l)}
 \le \frac l{2r-1}+\frac{l(l-1)}{r(2r-1)} .
\]
Apply \eqref{eq:moments} to finish.
\end{proof}

For fixed $r$, letting $m,q\to\infty$ gives
$(a/d,b/d)\to(1/r,1/(2r-1))$. These graphs are nonamenable
for large $m$ by the upper bound for $a$. Taking $r\to\infty$
gives Corollary~\ref{cor:sharpFactor}. Taking $r=2$ shows that
for every $\varepsilon>0$ some nonamenable example satisfies
\begin{equation}\label{eq:additiveExamples}
 a-b>(1/6-\varepsilon)d .
\end{equation}
To reach the largest discrepancy we need the lower curve near
$x=2-\sqrt2$, which lies between $1/2$ and $1$.

\section{The whole lower curve}\label{sec:mixture}

\begin{theorem}\label{thm:sharpEnvelope}
For every $0<x<1$, the point $(x,\f(x))$ is a limit of normalized
thresholds of nonamenable Cayley graphs of unbounded degree.
\end{theorem}

In Section~\ref{sec:flags} a step between fibers required the
two flags to share a single label. We will require them to share
a set of labels. Steps whose label sets contain a common point
should be usable together in a large finite subgraph. Conversely,
in a piece of a finite cell, the steps responsible for most of
the internal degree should have pairwise intersecting label sets.
We achieve both properties by putting a free product in a separate
coordinate for each pair of disjoint sets.

\subsection{The group and the edges}
Keep the $q$-element ground set $Q$, the $r$-set $J\subset Q$,
$2\le r<q$, and the flags $\sigma\in\Sym_Q$ with $A_\sigma=\sigma J$.
For a finite nonempty index set $I$ take subsets $L_i\subseteq Q$
of sizes at most $r$, allowing repetitions and the empty set.
Assume $\Sym_Q$ acts on $I$ so that $L_{\pi i}=\pi L_i$,
and some $L_i$ has size less than $r$.
Define
\[
 E_i=\{\sigma:L_i\subseteq A_\sigma\},\quad
 T_i=|E_i|,\quad W=\sum_{i\in I}T_i^2,\quad D=|I|^2 .
\]
All $T_i$ are positive.

Take a cyclic group $M$ of order $m\ge2$.
In each coordinate $(i,j)\in I^2$ place a copy of $*_{\ell\in I}M_\ell$.
Say the coordinate \emph{uses} $i$ and $j$ if
$i=j$ or $L_i\cap L_j=\varnothing$. Otherwise it uses no index.
For $c\in M$, define $u_i(c)$ to have the element $c$ of factor
$i$ in every coordinate using $i$ and the identity elsewhere.
Let $F$ be the subgroup of the direct product generated by all
these elements. The diagonal coordinates show that each
$i$ gives a copy of $M$ and that all $u_i(c)$, $c\ne1$, are
distinct as $(i,c)$ varies.

On $F\times\Sym_Q$ join
\[
 (x,\sigma)\quad\text{to}\quad(u_i(c)x,\tau)
 \quad\text{if}\quad c\ne1,\quad \sigma,\tau\in E_i .
\]
This is a simple Cayley graph of $F\rtimes\Sym_Q$.
Indeed, relabeling permutes both the coordinates and the factors
in each coordinate. The regular action is the one used in
Section~\ref{sec:flags}. To see connectivity, consider two flags
in one fiber that differ by a transposition. Their chosen sets
have at least $r-1$ common elements. By rotating a label of
size less than $r$ we obtain an $L_i$ in that intersection.
An out-and-back move through $i$ connects the flags.
Transpositions generate $\Sym_Q$, and so we may change flags
at will within each fiber. Every step in $F$ is then available.
Summing degrees over one fiber gives
\begin{equation}\label{eq:regular}
 hd=(m-1)W,\qquad h=q! .
\end{equation}

\subsection{Large finite subgraphs}
For $z\in Q$, the copies of $M$ indexed by $i$ with $z\in L_i$
have pairwise disjoint coordinate supports. They generate a
finite subgroup $F_z$. Take the flags with $z\in A_\sigma$
in all fibers over $F_z$. There are $hr/q$ such flags per fiber.
Counting just the steps through $i$ with $z\in L_i$ gives
\[
 a\ge\frac{(m-1)\sum_{i:z\in L_i} T_i^2}{hr/q}.
\]
Average this inequality over $z$ and use \eqref{eq:regular} to obtain
\begin{equation}\label{eq:stars}
 \frac ad\ge\sum_{i\in I}\frac{T_i^2}{W}\frac{|L_i|}{r}.
\end{equation}

\subsection{The restriction on partitions}
Call an index $i$ active at $x\in F$ if the word of $x$ in every
coordinate using $i$ begins with a syllable from factor $i$.
Two distinct active indices have intersecting label sets.
Otherwise their common coordinate would have to begin in two
different factors. For each $x,i$ there are at most $D$ choices
of $c\ne1$ for which $i$ fails to be active at $u_i(c)x$.
Indeed there is at most one cancellation in each coordinate
using $i$.

For a finite cell $K$ write $C_x$ for its piece at $x$ and
$c_i(C)=|C\cap E_i|$. A pair of fibers $x,y=u_i(c)x$ contributes
$c_i(C_x)c_i(C_y)$ edges. If $i$ is active at both ends, bound
this product by half the sum of the squares. If it is inactive
at $y$, charge at most $T_i c_i(C_x)$ to $x$, and symmetrically
if it is inactive at $x$. Counting twice when both are inactive
only increases the bound. Thus
\[
 2e(K)\le \sum_x\left[
 (m-1)\sum_{i\text{ active at }x}c_i(C_x)^2+
 2D\sum_i T_i c_i(C_x)\right].
\]
The activity condition depends on the position of the root.
To obtain a translation-invariant bound, put
\[
 U(C)=\max_{j\in I}
     \sum_{\substack{i:\ L_i=\varnothing\ \mathrm{or}\\
                         L_i\cap L_j\ne\varnothing}}
               c_i(C)^2.
\]
If there is an active index, take it for $j$. This shows that
$U(C_x)$ bounds the sum over active indices even for a sole
active index with empty label set. The claim is automatic when
there is no active index.

Apply the fiber mass transport of Section~\ref{sec:flags} with
the per-piece bound $(m-1)U(C)+2D\sum_i T_i c_i(C)$.
For any partition $\mathcal P$ of a fiber,
$\sum_{C\in\mathcal P} c_i(C)=T_i$. Using \eqref{eq:regular}
we obtain
\[
 \frac bd \le \frac{2D}{m-1}
   +\max_{\mathcal P}\frac1W\sum_{C\in\mathcal P}U(C).
\]

There is a useful probabilistic form of the second term.
Pick $i$ with probability $T_i^2/W$, write $L=L_i$,
then sample $\sigma,\tau$ independently and uniformly in $E_i$.
Assign to each flag a set $Z(\sigma)\subseteq Q$ of size at most $r$.
Call the trial a success if
\[
 Z(\sigma)=Z(\tau)
 \quad\text{and}\quad
 \bigl(L=\varnothing\ \text{or}\ L\cap Z(\sigma)\ne\varnothing\bigr).
\]
Given $\mathcal P$, assign to each flag of a piece $C$ the same
$L_j$ attaining the maximum in $U(C)$. Successes with both flags
in $C$ contribute $U(C)/W$. The full success probability
can be larger, since flags in different pieces can have equal
assigned sets. Consequently
\begin{equation}\label{eq:trial}
 \frac bd\le\frac{2D}{m-1}+\max_Z\PP\{\text{success}\}.
\end{equation}
In particular we may fix an arbitrary assignment $Z$ \emph{before}
exposing any of the randomness in the trial.

\subsection{Mixing the intersection sizes}
Let $2\le r<N\le q$, and fix $Q_0\subseteq Q$ of size $N$
containing $J$. For a set $P\subseteq Q$ of size at most $r$
let $T(P)=|\{\sigma:P\subseteq A_\sigma\}|$.
For each ordered pair $\alpha=(\gamma,\eta)\in\Sym_{Q_0}^2$ put
\[
 P_\alpha=\gamma J\cap\eta J,\qquad
 n_\alpha=\prod_{\beta\ne\alpha}T(P_\beta)^2 .
\]
For each $\alpha$ and $\pi\in\Sym_Q$ include $n_\alpha$ indices
with label set $\pi P_\alpha$. The action of $\Sym_Q$ multiplies
$\pi$ on the left and leaves the other data unchanged.
An exchange of an element in $J$ with one outside it gives an
intersection of size $r-1$, as required for connectivity.

Since $T(\pi P)=T(P)$, the total weight for each $(\alpha,\pi)$
is the same product $\prod_\beta T(P_\beta)^2$.
The trial in \eqref{eq:trial} therefore generates $L$ by
taking independent uniform $\gamma,\eta,\pi$ and setting
$L=\pi(\gamma J\cap\eta J)$. If $l=|L|$ and $c=\E l=r^2/N$,
\eqref{eq:stars} gives
\[
 \frac ad\ge \frac cr=\frac rN.
\]

\subsection{From a successful trial to a selector}
Fix a total order on $Q$. For the given assignment $Z$,
let $f(\sigma)$ be the first element of $A_\sigma\cap Z(\sigma)$
when this is nonempty, and otherwise the first element of
$A_\sigma$. Write $A=A_\sigma$ and $B=A_\tau$.
If the trial succeeds with $L\ne\varnothing$, then
$f(\sigma)=f(\tau)$ unless
\[
 (A\setminus L)\cap Z(\tau)\ne\varnothing
 \quad\text{or}\quad
 (B\setminus L)\cap Z(\sigma)\ne\varnothing .
\]
Indeed, off these events the two nonempty intersections used by
the selectors coincide with $L\cap Z(\sigma)$.

Each exceptional event has probability at most $r^2/(q-r)$.
For the first, condition on $L$ and the opposite flag $\tau$,
which determines $Z(\tau)$. The set $A\setminus L$ is then a
uniform $(r-l)$-subset of $Q\setminus L$. Its expected intersection
size with $Z(\tau)$ is at most $r(r-l)/(q-l)$. Interchange the
flags for the second event. The same bound applies to the
probability of extra overlap, $(A\cap B)\setminus L\ne\varnothing$,
by using $B$ in place of $Z(\tau)$.

Next compare the trial to a pair of flags with chosen sets
\[
 A'=\pi\gamma J,\qquad B'=\pi\eta J .
\]
Given these sets, choose independent uniform permutations
$\sigma',\tau'$ realizing them as images of $J$. For fixed
$\gamma,\eta$, the genuine trial conditional on no extra overlap
has this law. In fact both laws of the ordered chosen sets are
invariant under simultaneous permutations of $Q$ and supported
on pairs of $r$-sets with intersection size $l$. This is a single
orbit, since a pair is specified up to relabeling by the sizes
of its four membership classes. Conditional on the sets the flags
are independent uniform realizations. Here the conditioning event
has positive probability, since $|A'\cup B'|\le N\le q$.
It follows by discarding extra overlaps that
\[
 \PP\{f(\sigma)=f(\tau)\}
 \le\PP\{f(\sigma')=f(\tau')\}+\frac{r^2}{q-r}.
\]

To bound the right side, extend $\gamma,\eta$ to permutations of
$Q$ fixing the complement of $Q_0$. Take $\sigma'=\pi\gamma\rho$
and $\tau'=\pi\eta\rho'$ for independent uniform elements
$\rho,\rho'$ of the setwise stabilizer of $J$, independent of
$\pi,\gamma,\eta$. This realizes exactly the required conditional
law of the flags. Fix $\pi,\rho,\rho'$.
The functions $\gamma\mapsto\pi^{-1}f(\pi\gamma\rho)$ and
$\eta\mapsto\pi^{-1}f(\pi\eta\rho')$ are selectors on $Q_0$.
Since $\gamma,\eta$ are independent, Lemma~\ref{lem:selector}
bounds agreement by $\E[l/(2r-l)]$. We have proved
\begin{equation}\label{eq:agreement}
 \max_Z\PP\{\text{success}\}
 \le \E\left[\frac{l}{2r-l}+\ind_{\{l=0\}}\right]
             +\frac{3r^2}{q-r}.
\end{equation}
The random choice of intersection size is useful here.
For selection with a prescribed intersection size, see the
spectral argument in \cite{Chen}. Mixing the
sizes allows the independent selection bound directly.

\subsection{Controlling the error}
For $0\le l\le r$ and $0<c\le r$, the exact remainder in
the tangent approximation to $l/(2r-l)$ at $c$ is
\[
 \frac{2r(l-c)^2}{(2r-l)(2r-c)^2}\le\frac{2(l-c)^2}{c^2}.
\]
The indicator of $l=0$ is bounded by $(l-c)^2/c^2$.
By \eqref{eq:moments} on $Q_0$, the variance of $l$ is at most
$r$. Thus, with $p=r/N$,
\[
 \frac ad\ge p,\qquad
 \frac bd\le \f(p)+\frac{3}{rp^2}+
                 \frac{3r^2}{q-r}+\frac{2D}{m-1}
\]
by \eqref{eq:trial} and \eqref{eq:agreement}. For fixed $r,N,q$
the index set, hence $D$, is independent of $m$. By \eqref{eq:regular}
every $\delta>0$ therefore admits graphs of arbitrarily large
degree with
\begin{equation}\label{eq:envelopeEstimate}
 \frac ad\ge p,\qquad
 \frac bd< \f(p)+\frac{3}{rp^2}+\frac{3r^2}{q-r}+\delta .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:sharpEnvelope}]
Take $N\to\infty$ and $r=\lfloor xN\rfloor$, so $p\to x$.
Choose $q$ with $r^2/(q-r)\to0$ and then $m$ with
$D/(m-1)\to0$. Let $d\to\infty$ in these choices.
We have
\[
 \f(p)\le\f(a/d)\le b/d\le\f(p)+o(1).
\]
The strictly increasing continuous function $\f$ has continuous
inverse, giving the stated limit. Since $\f(x)<1$, eventually
$b<d$ and hence $a<d$ by Theorem~\ref{thm:universal}.
\end{proof}

\section{Interpolation and the limit region}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:closedRegion}]
Theorem~\ref{thm:universal} gives necessity, since the indicated
region is closed. By Theorem~\ref{thm:sharpEnvelope}, all points
$(p,\f(p))$ are limits, including the endpoints by approximation.

By Theorem~\ref{thm:addThresholds}, taking a Cartesian product
with a clique of order $k+1$ adds $k$ to $d,a,b$. For $k=0$
use the original graph.
Consequently a limit point can be joined to $(1,1)$ by an entire
segment of limit points. For weight $0<\lambda\le1$ on the first
point take $k=\lfloor d(1-\lambda)/\lambda\rfloor$ in the
approximating graphs. Then $d/(d+k)\to\lambda$ and the graphs
remain nonamenable. For an admissible $(x,y)$ with $x<1$, put
\[
 p=\frac{2(x-y)}{1-y},\qquad
 \lambda=\frac{1-x}{1-p}.
\]
The inequalities on $x,y$ imply $0\le p\le x$ and
$0<\lambda\le1$. Substitution gives
$(x,y)=\lambda(p,\f(p))+(1-\lambda)(1,1)$, as required.
\end{proof}

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(217,170)(-14,-12)
\thinlines
\put(0,0){\vector(1,0){149}}
\put(0,0){\vector(0,1){146}}
\put(153,0){\makebox(0,0)[l]{$x$}}
\put(0,149){\makebox(0,0)[b]{$y$}}
\put(-5,-5){\makebox(0,0)[r]{$0$}}
\put(135,-4){\makebox(0,0)[t]{$1$}}
\put(-4,135){\makebox(0,0)[r]{$1$}}
\qbezier[35](0,135)(67.5,135)(135,135)
\qbezier[35](135,0)(135,67.5)(135,135)
\qbezier[35](45,27)(90,81)(135,135)
\thicklines
\put(0,0){\line(1,1){135}}
\qbezier(0.0,0.00)(11.25,5.60)(22.5,12.27)
\qbezier(22.5,12.27)(33.75,18.94)(45.0,27.00)
\qbezier(45.0,27.00)(56.25,35.05)(67.5,45.00)
\qbezier(67.5,45.00)(78.75,54.93)(90.0,67.50)
\qbezier(90.0,67.50)(101.25,80.04)(112.5,96.43)
\qbezier(112.5,96.43)(123.75,112.75)(135.0,135.00)
\put(45,27){\circle*{4}}
\put(135,135){\circle*{4}}
\put(83,102){\makebox(0,0)[r]{$y=x$}}
\put(143,55){\makebox(0,0)[l]{$y=\varphi(x)$}}
\put(73,19){\makebox(0,0)[l]{$(p,\varphi(p))$}}
\put(143,137){\makebox(0,0)[l]{$(1,1)$}}
\thinlines
\put(49,26){\line(3,-1){20}}
\put(140,56){\line(-3,1){42}}
\end{picture}
\caption{The limit region lies between the solid curves.
The dotted segment from $p=1/3$ illustrates interpolation
by a Cartesian product with a clique.}\label{fig:region}
\end{figure}

\subsection{Sharp constants}
Theorem~\ref{thm:strictBound} excludes the lower curve on
each nonamenable graph. The limit region gives the following
optimal constants.

\begin{corollary}\label{cor:sharpFactor}
For every $\varepsilon>0$ some nonamenable Cayley graph satisfies
$b<(\tfrac12+\varepsilon)a$.
\end{corollary}
\begin{corollary}\label{cor:sharpDiscrepancy}
For every $\varepsilon>0$ some nonamenable Cayley graph satisfies
$a-b>(\gap-\varepsilon)d$.
\end{corollary}
\begin{proof}
On the lower curve $\f(x)/x\to1/2$ as $x\downarrow0$, and
$x-\f(x)=\gap$ at $x=2-\sqrt2$. Approximate the corresponding
points with positive first coordinate. Section~\ref{sec:flags}
gives a direct construction for Corollary~\ref{cor:sharpFactor}.
\end{proof}

\section{Approximation at every large degree}
\begin{proof}[Proof of Theorem~\ref{thm:uniformRegion}]
Let $R$ be the compact region of Theorem~\ref{thm:closedRegion}.
For each point of $R$ choose a nonamenable Cayley graph whose
normalized pair is within $\varepsilon/2$ in the maximum norm.
The open balls of that radius centered at the chosen pairs
cover $R$. Keep a finite subcover, and let $Q$ be the largest
degree among the retained graphs.

Given a target point, take a graph of degree $q$ from this
list whose ball covers the point. For a prescribed $d\ge Q$
write $d=mq+r$ with $0\le r<q$. Use the Cartesian product
of $m$ copies of this graph and, for $r>0$, a clique of order
$r+1$. By \eqref{thm:productThresholds} this is a nonamenable
Cayley graph of degree $d$. Its normalized pair is obtained
by moving a fraction $r/d$ of the way from the chosen pair
toward $(1,1)$. This costs at most $Q/d$ in each coordinate.
Take $d>2Q/\varepsilon$ to get \eqref{thm:exactDegreeRegion}.
The converse follows from Theorem~\ref{thm:closedRegion}.
\end{proof}

\section{Finite sets on a free tree}\label{sec:windows}

\subsection{Coordinates and windows}
Let $F$ be free on a finite basis $A$. Fix an embedding
$u:F\to\G$ and representatives $(g_h)_{h\in H}$ such that
every element of $\G$ has a unique form $u(x)g_h$, with $H$
finite. For a finitely generated virtually free group such data
exist. Indeed, with any finite-index free subgroup the factors
$g_h s g_k^{-1}$ lying in that subgroup, for $s\in S$, generate it
by following the successive cosets of a word. Thus a free basis
is finite. The input table records $k$ and the reduced word $w$
for each pair $(h,s)$ in
\[
 g_h s=u(w)g_k .
\]
Use the coordinates
\[
 (x,h)\ \longleftrightarrow\ u(x^{-1})g_h.
\]
Right multiplication by $s$ then sends $(x,h)$ to
$(w^{-1}x,k)$. Left multiplication by $u(z^{-1})$ acts by the
shift $(x,h)\mapsto(xz,h)$. Write $D=A\sqcup A^{-1}$ and
$\bar i=i^{-1}$ for $i\in D$. Our tree has vertex set $F$ and
neighbors $ix$ of $x$.

A \emph{window} $B\subset F$ will be finite, contain $1$, and be
connected for the edges $z\leftrightarrow zi$. We require it to
contain the first coordinate of each neighbor of every $(1,h)$.
Set $L=B\times H$. The bag at $x$ consists of the vertices
$(zx,h)$ in slots $(z,h)\in L$. The home bag of $(x,h)$
is at $x$, where it occupies slot $(1,h)$. The bags at $x$ and $ix$ have overlapping
slots $(z,h)$ and $(z',h')$ precisely when
\begin{equation}\label{eq:virtOverlap}
 h=h',\qquad z=z'i.
\end{equation}
The centers whose bags contain $(y,h)$ are $z^{-1}y$, $z\in B$.
They form a connected subtree, since right steps in $B$ give
left steps between these centers.

\begin{lemma}\label{lem:windowExists}
A window covering the neighbors of the central fiber exists.
\end{lemma}
\begin{proof}
Take the identity and all prefixes of the reduced words
$w^{-1}$ supplied by the table.
\end{proof}

\begin{lemma}\label{lem:queryWindow}
For any list $q$, one can choose the window with a table of slots
$T(h,i)\in L$ representing $g_hq_i$ in the bag at $1$.
\end{lemma}
\begin{proof}
Follow a word for $q_i$ from each $(1,h)$ using the transitions.
Include the first coordinates of these destinations and all
their prefixes.
\end{proof}

\subsection{The potential inequalities}
A mask $s:L\to\{0,1\}$ records membership in a set. Write
$s\equiv_i t$ if the values agree at slots satisfying
\eqref{eq:virtOverlap}, with $s$ in the first bag and $t$ in
the second. A field of masks on the tree is legal if it agrees
on all such overlaps. Each legal field of finite support comes
from a unique finite vertex set $K$. Indeed, all copies of a
vertex have the same value by the subtree property, and its home
bag records the value. Conversely any finite set gives such a
field since every vertex occurs in finitely many bags.

Let $n(s)$ count the marked home slots. Let $r(s)$ count ordered
adjacent pairs of marked slots with first slot at home, using
the edges of the bag at $1$. For a real $t$ put
$f_t(s)=r(s)-t n(s)$. Summing over the field gives
$2|E(X[K])|-t|K|$. In particular a bound at $t$ means that
every legal field of finite support has nonpositive total score.

For $i\in D$, delete the edge from $1$ to $i$ and consider the
component of $1$. Call it the cone missing $i$. Introduce a real
unknown $U_{i,s}$ for each such cone and top mask. With $0$ the
empty mask, impose
\begin{equation}\label{eq:virtCone}
\begin{aligned}
  U_{i,0}&\ge 0,\\
  U_{i,s}&\ge f_t(s)+\sum_{j\ne i} U_{\bar j,s_j}
    &&\text{if }s\equiv_j s_j\text{ for each }j\ne i,\\
  0&\ge f_t(s)+\sum_{j\in D}U_{\bar j,s_j}
    &&\text{if }s\equiv_j s_j\text{ for each }j\in D .
\end{aligned}
\end{equation}
Each line ranges over all choices indicated. Minimize $t$.
For $D=\varnothing$ the last line just bounds each $f_t(s)$.

\begin{lemma}\label{lem:coneCriterion}
There are feasible $U$ at $t$ if and only if $t$ bounds the mean
degree of every nonempty finite induced subgraph.
\end{lemma}
\begin{proof}
For a legal field of finite support, work inward from a ball
containing its support. Entirely empty branches are bounded by
the first inequality. Right translating a branch at child $j$
back to $1$ gives the cone missing $\bar j$. The second
inequality bounds the sum on each cone in turn, and the last
bounds the total by zero.

Conversely, assume all totals are nonpositive. Define $U_{i,s}$
to be the supremum of the sums on the cone missing $i$ over
restrictions of legal fields of finite support with mask $s$
at $1$. Such a field exists for every $s$, by taking exactly
the marked vertices of the top bag. Fix this extension outside
the cone. Any candidate on the cone can be used with this
exterior, since the cut edge tests only the top mask against
the exterior neighbor. Thus the supremum is finite, bounded by
the negative of the fixed exterior score.

The empty field gives the first inequality. For the second, fix
$s$ at $1$ and the allowed child masks. Choose the child
restrictions independently with scores arbitrarily close to
their respective suprema. Place them on the indicated branches
by right translation. On the missing branch use the fixed
extension for $s$. The resulting field is legal because every
edge between pieces meets the top. Taking suprema gives the
second inequality. Using all branches and the total bound gives
the last one.
\end{proof}

\begin{proposition}\label{prop:finiteExact}
The minimum in \eqref{eq:virtCone} equals $a$, with a rational
minimizer $(a,U)$. Thus $d-a$ is the rational boundary infimum.
\end{proposition}
\begin{proof}
By the lemma the feasible $t$ form $[a,\infty)$, with
$0\le a\le d$. All coefficients are rational. To recall the
elimination argument used throughout, eliminating a variable
from a finite system of weak linear inequalities amounts to
comparing every lower bound on it with every upper bound and
retaining all independent inequalities. The projection is
again a finite system of weak inequalities. At rational
values of the remaining variables one may choose a rational
point of the allowed interval, also when an endpoint is
unbounded. Projecting onto $t$ and back-substituting at its
lower endpoint proves the assertion.
\end{proof}

For rationality alone there is another route. Regard the
possible top and child masks in \eqref{eq:virtCone} as
productions of a context-free grammar, with a nonterminal
for each cone type and mask, and a start production at the
root. Emit $n(s)$ copies of one terminal and $r(s)$ of another.
An empty cone may terminate immediately. Finite derivations
describe precisely the legal fields of finite support up to
the choice of where to stop empty branches. Parikh's theorem
\cite{Parikh} makes the pairs $(|K|,2|E(X[K])|)$ semilinear.
Discard linear sets supported on $(0,0)$. In each remaining
linear set the supremum of the ratio is the largest
slope of a nonzero base or period vector, by taking the
corresponding period repeatedly if necessary. A vector of zero
first coordinate can only be zero since $r\le d n$ for the
totals. The potential program supplies a direct certificate of
the bound.

\section{The program for invariant partitions}\label{sec:tags}

\subsection{Labels and orientations}
Fix the same window $B$. A tag $s$ consists of maps
\[
 \lab_s:L\to L,\qquad \rho_s:L\to D\cup\{*\}.
\]
Slots with equal labels belong to one part of the bag. A label
may point in a direction or have no arrow, denoted by $*$.
Unused labels are harmless. For a step $i$ call $s,t$
\emph{compatible} if some permutation $\pi$ of $L$ satisfies
the following for all overlapping slots $u,v$ as in
\eqref{eq:virtOverlap}. First,
$\pi(\lab_s(u))=\lab_t(v)$. Second, exactly one of
\[
 \rho_s(\lab_s(u))=i,\qquad \rho_t(\lab_t(v))=\bar i
\]
holds. Thus a shared vertex matches the corresponding labels,
and each such matched pair orients the tree edge. An arrow is
allowed even if there is no shared witness in its direction.

The variables $w_s$ and $p^i_{st}$ represent tag frequencies
and ordered edge frequencies. Take $i\in A$ in the edge
variables, with inverse steps read backwards. Write $\B$ for
the polytope
\begin{equation}\label{eq:virtBalance}
\begin{aligned}
 &w_s,p^i_{st}\ge0,\qquad \sum_s w_s=1,\\
 &\sum_t p^i_{st}=w_s,\qquad \sum_s p^i_{st}=w_t,\\
 &p^i_{st}=0\quad\text{if $s,t$ are incompatible for step $i$.}
\end{aligned}
\end{equation}
Let $R(s)$ count ordered adjacent pairs of slots in the bag
at $1$ with first slot at home and both labels equal. The
objective to maximize is
\begin{equation}\label{eq:virtValue}
 V(w)=\frac1{|H|}\sum_s w_s R(s).
\end{equation}

\begin{lemma}\label{lem:tagFrequencies}
Each invariant finite-cell partition has balanced frequencies
$(w,p)\in\B$ with $V(w)$ equal to \eqref{eq:virtDegree}.
\end{lemma}
\begin{proof}
Choose a root vertex in every nonempty finite set, equivariantly
under the shifts by $F$. Indeed, if a shift preserves a nonempty
finite set, some positive power fixes a vertex, and the shift
is trivial since $F$ is torsion-free. Choose a root for one set
per orbit and transport it to all translates. This is a choice
on a countable discrete space. A cell as a finite set is a
measurable function of the partition at any one of its vertices.

In each bag label a visible cell by its first slot in a fixed
ordering on $L$. Point this label from the bag center toward
the first coordinate of the root of the entire cell, along the
unique tree path. At that coordinate set the arrow to $*$.
Use $*$ on unused labels. Across an edge, the partial matching
between labels witnessed on the overlap is a bijection of
subsets and extends to a permutation. Each matched cell has
its root on exactly one side of the edge, proving compatibility.
No connectivity of the cell is required.

Use the distribution at $1$ for $w$ and that at $(1,i)$ for
$p^i$. Shift invariance gives \eqref{eq:virtBalance}. The count
$R$ sums the internal degrees at $(1,h)$ over $h\in H$. Full
$\G$-invariance makes each expectation equal to the one at the
identity.
\end{proof}

\subsection{Matching and cutting}
Here is the converse needed for degrees. The construction records
more information than the degree, to be used in
Section~\ref{sec:marginals}.

\begin{lemma}\label{lem:phaseCut}
For rational $(w,p)\in\B$ and any $\varepsilon>0$ there is a
periodic law with expected internal degree greater than
$V(w)-\varepsilon$.
\end{lemma}

\begin{proof}
\emph{Realizing the frequencies.}
Take a common denominator $N$ and a set $\Omega_0$ of $N$ points
with $Nw_s$ copies of each tag $s$. For each $i\in A$ choose a
permutation $\sigma_i$ of the points with exactly $Np^i_{st}$
points of tag $s$ sent to tag $t$. This is possible by dividing
the source and target lists according to the row and column
sums and pairing corresponding parts. For every step
$\alpha\mapsto\sigma_i\alpha$ choose a witnessing permutation
$\pi_{i,\alpha}$ of the labels. This is Bowen's matching
construction \cite{Bowen}, with the label matchings specified.

\emph{Phases.}
Fix $n\ge2$ and enlarge the uniform sample space to
$\Omega=\Omega_0\times(\Z/n\Z)^L$. A generator $i$ moves
$(\alpha,\theta)$ to $(\sigma_i\alpha,\theta')$. If the source
tag is $s$ and $\pi=\pi_{i,\alpha}$, set
\[
 \theta'_{\pi(j)}=
 \begin{cases}
    \theta_j-1,&\rho_s(j)=i,\\
    \theta_j+1,&\text{otherwise}.
 \end{cases}
\]
These permutations, with inverses for reverse steps, define an
action $x\mapsto A_x$ of $F$ on $\Omega$. At bag $x$ read the
tag and phases from $A_x\omega$. By construction, along an edge
with matched labels the phase decreases by one modulo $n$ in
the direction of the arrow. For an arrow from the second bag
back to the first, this follows from the second line of the
formula and the orientation rule.

\emph{Finite cells.}
For fixed $\omega$ consider the following map on $F\times L$.
From $(x,j)$ follow the arrow of $j$ at $x$, replacing $j$ by
its image under a witnessing label permutation for the oriented
step, chosen as a function of the sample at $x$ and the
direction. One can use the inverse permutation for a reverse
step. With no arrow stay in place. This defines a map even on
labels for which the move has no witness. The \emph{anchor} of $(x,j)$ is the pair
reached
by iterating the map exactly $k$ times, where $k\in\{0,\dots,n-1\}$
represents its starting phase. A matched arrow with nonzero
starting phase has equal anchors at its two ends, since the
receiving phase is represented by $k-1$.

Give each vertex $(x,h)$ the anchor of the label at its home
slot $(1,h)$ in bag $x$. Equal anchors define a partition $C_\omega$.
An anchor can be reached only from centers within distance
$n-1$, so each cell is finite. Right translation by $z$ takes
this partition to $C_{A_{z^{-1}}\omega}$, since
$A_{xz}A_{z^{-1}}=A_x$ and the first coordinate of every anchor
is translated by $z$.

\emph{Local agreement.}
Consider the event that no label has phase zero at any center
$z^{-1}y$ with $z,y\in B$. Its probability is at least
\begin{equation}\label{eq:virtGood}
 1-\frac{|B|^2|L|}{n},
\end{equation}
since every $A_x$ preserves the uniform distribution.
For any vertex $(y,h)$ in the bag at $1$, this event covers
all occurrences of the vertex, including the path to its home
bag. Its anchor agrees along that path. Thus equal labels in
the bag at $1$ imply equal cells on this event. In particular
the sum of internal degrees at the home slots is at least the
reward of the observed tag.

\emph{Averaging over the cosets.}
Use the uniform list of partitions pulled back by $v\mapsto
g_hv$ for $(h,\omega)\in H\times\Omega$. In group notation its
cell at $v$ is
\[
 g_h^{-1} C_\omega(g_h v).
\]
For translation by $g\in\G$, choose $h'$ with
$g_{h'}g=u(z^{-1})g_h$. Right multiplication by $g^{-1}$
on the cosets permutes $h\mapsto h'$, and the associated
permutation $\omega\mapsto A_{z^{-1}}\omega$ transports the
cells as required. No normality is needed. The expected degree
at the identity is the average expected degree over the home
slots before this pullback. As $0\le R\le d|H|$, the average
is at least $V(w)-d|B|^2|L|/n$ by \eqref{eq:virtGood}. Take $n$
large.
\end{proof}

\begin{proposition}\label{prop:invariantExact}
The maximum of $V$ on $\B$ is rational with a rational
maximizer. It equals the supremum of the internal degree for
periodic laws, that for invariant finite-cell partitions, and
the finite-cluster bond threshold $b$.
\end{proposition}
\begin{proof}
The singleton partition gives feasibility by
Lemma~\ref{lem:tagFrequencies}. The constraints are rational and
all variables are in $[0,1]$. Elimination as in
Proposition~\ref{prop:finiteExact} gives the rational maximum and
a rational witness. Lemmas~\ref{lem:tagFrequencies}
and~\ref{lem:phaseCut} give opposite bounds, and completion
within cells gives the bond formulation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:virtuallyFree}]
Apply Lemma~\ref{lem:windowExists} and
Propositions~\ref{prop:finiteExact} and~\ref{prop:invariantExact}.
All indices and compatibility tests in these programs are
finite and can be listed using only the transition table and
free reduction.
\end{proof}

\section{The whole pattern distribution}\label{sec:marginals}

Choose $B$ and $T$ as in Lemma~\ref{lem:queryWindow}. For a tag
$s$ and $h\in H$, write $o(s,h)$ for the pattern of equality
among $\lab_s(T(h,i))$, $i\in I$. For any matrix $o$ put
\begin{equation}\label{eq:virtProjection}
 \Phi_q(w,p)_o
   =\sum_s w_s\frac{|\{h\in H:o(s,h)=o\}|}{|H|}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:marginalExact}]
The construction of tags in Lemma~\ref{lem:tagFrequencies}
applied to an invariant finite-cell partition gives its pattern
distribution by \eqref{eq:virtProjection}. Indeed, the
observation at $g_hq$ has the law of the one at $q$.
Thus $\Pp(q)\subseteq\F(q)\subseteq\Phi_q(\B)$. The image is
compact and has a rational description by linear elimination.

For the opposite inclusion fix a rational point of $\B$ and
apply the construction of Lemma~\ref{lem:phaseCut}. To see why
distinct labels in the same bag can be kept apart, we transport
all labels to the bag at $1$.

Define another action $x\mapsto P_x$ of $F$, this time on
$\Omega\times L$. On a generator, use
\[
 P_i(\omega,j)=(A_i\omega,\pi_{i,\alpha}(j)),
 \qquad \omega=(\alpha,\theta),
\]
with the inverse permutation for the reverse generator. For a
label $j$ at $x$ define its transported value by
\[
 \kappa_\omega(x,j)=P_{x^{-1}}(A_x\omega,j).
\]
At each fixed $x$ this is injective in $j$. Across a witnessed
match from $(x,j)$ to $(ix,j')$, in either direction, the
transported values agree, since $P_{(ix)^{-1}}P_i=P_{x^{-1}}$.
Therefore every occurrence of a vertex gives the same
transported value as at home, even when the phase vanishes.

As the key of a vertex take its home anchor together with its
home transported value. If every move uses the permutations
defining $P$ and their inverses, the transported value is
already constant along all moves and can be read from the
anchor. Recording both allows independent choices on labels
without witnesses. Equality of keys gives finite cells. The
partition is equivariant under free shifts, because
\[
 \kappa_{A_{z^{-1}}\omega}(xz,j)
       =P_{z^{-1}}\kappa_\omega(x,j).
\]
On the event in \eqref{eq:virtGood}, equal labels in the bag
at $1$ give equal anchors and transported values. Unequal
labels there give distinct transported values by injectivity.
The observed partition on the entire bag is therefore exact.
After averaging over cosets this couples the pattern of a
periodic law to \eqref{eq:virtProjection} with error probability
at most $|B|^2|L|/n$. This controls total variation. Each cell has at
most $|H|$ times the size of a tree ball of radius $n-1$,
independently of the denominator of the point. Let $n$ increase.

Finally, rational feasible points are dense in $\B$. Intersect
with arbitrarily small closed rational boxes around any given
point and back-substitute after linear elimination. Continuity
of $\Phi_q$ proves the result.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:signedOptimum}]
Maximize the linear combination of the coordinates
\eqref{eq:virtProjection} with the specified rational
coefficients. Rational elimination gives an optimal rational
point, and continuity gives the two suprema.
\end{proof}

\subsection{Relation to amenability}
A partition is an equivalence relation. Give the space of such
relations the topology of pointwise convergence of their
indicators. On a countable group, laws converge weakly exactly
when all finite pattern distributions converge. In particular, on virtually free groups
periodic laws are dense among invariant finite-cell laws by
taking increasing lists. Also, projection to a fixed list
commutes with taking weak closure of the laws, by compactness
of the space of laws on this closed subspace of
$\{0,1\}^{\G\times\G}$.

Jard\'on-S\'anchez, Mellick, Poulin and Wr\'obel
\cite[Theorem 1.2 and Proposition 3.11]{JMPW} identify the
weak closure of the invariant finite-cell laws on an exact
group with the amenable invariant random equivalence relations.
Virtually free groups here are exact since they are hyperbolic
(see \cite[Section~2.1]{JMPW}). Thus \eqref{eq:virtProjection}
describes precisely the marginals of these amenable laws.
Attainment for them is compatible with nonattainment for
finite cells.

\subsection{An obstruction from the square lattice}
Suppose $\Lambda$ is a subgroup of a countable group $\G$ and
$t\in\Lambda$ has infinite order. For $Q\subset\Lambda$ finite,
read the bits $\ind_{\{v\sim vt\}}$, $v\in Q$, from the partition
on $Q\cup Qt$. The induced linear map sends the closed marginal
set for $\G$ onto the set of $Q$-marginals of invariant binary
fields on $\Lambda$.

Indeed, inclusion follows by invariance and compactness of the
binary marginal set. Conversely, given an invariant binary field
on $\Lambda$, open the edge from $v$ to $vt$ whenever the bit
at $v$ is one, except that on each line $v\langle t\rangle$
we close every $m$th edge using an independent uniform offset,
independent of the field. This is invariant and its components
have at most $m$ vertices. Since each line is a tree, the read
bit can differ from the given bit only at a cut, with
probability at most $1/m$. Use independent copies on the left
cosets of $\Lambda$ in $\G$. Translations permute these cosets
and act in their chosen coordinates by translations in
$\Lambda$. Letting $m$ grow proves surjectivity.

For $\Lambda\cong\Z^2$ the binary marginals on a sufficiently
large square do not form a polytope. Indeed, by Chazottes,
Gambaudo, Hochman and Ugalde \cite[Theorem 8]{CGHU} a disk is
a linear image of a face of such a marginal set. Consequently
on any group containing $\Z^2$ some closed marginal set of
finite-cell laws fails to be polyhedral.

\section{Integer tilings on a free group}\label{sec:integer}

Translation and division by a common divisor preserve the
tiling question. Indeed, a tiling by $cA$ restricts on each
residue class modulo $c$ to a copy of a tiling by $A$, and the
converse follows by using a copy on every class. Thus the
theorem applies, after normalization, to any finite integer
tile candidate with at least two elements. In particular,
Theorem~\ref{thm:virtuallyFree} gives an independent decision
procedure. The elementary period test below is much smaller.

\subsection{The tree of horizontal lines}
Use the inverse coordinates $x=g^{-1}$, so translations act
on the right. Write
\[
 P(x)=\{u^i x:i\in A\}.
\]
We call $P(x)$ the port at $x$. Contract the horizontal
$u$-lines in the ordinary free tree to vertices. The quotient
is a tree, since contraction of disjoint subtrees preserves
connectedness and cannot create a cycle. Each edge comes from
a unique vertical edge between $x$ and $v^\epsilon x$.

\begin{lemma}\label{lem:axisGraph}
The set $S_A$ generates $F_2$ and has $2k^2$ elements.
\end{lemma}
\begin{proof}
The words in \eqref{eq:generators} are reduced, distinct and
closed under inverses. The set contains $v$ and $u^jv$ for
$j\in A$, so its generated subgroup contains $u$ by the gcd
condition. Adjacency in inverse coordinates is by left
multiplication by the displayed words. The edge starting
at $u^i x$ and ending at $u^j v^\epsilon x$ has this unique
description in the given direction. Thus above each edge
of the quotient tree lies a complete bipartite graph on
$P(x)$ and $P(v^\epsilon x)$. These bipartite graphs
partition the edge set.
\end{proof}

\begin{lemma}\label{lem:gateEstimate}
For any finite $A$ containing $0$, let $K$ be a finite set
of $M$ vertices spanning $E$ edges in the graph of
\eqref{eq:generators}. There are $t$ disjoint ports in $K$
such that
\begin{equation}\label{eq:capacity}
 k(M-kt)\le (2k-1)(kM-E).
\end{equation}
\end{lemma}
\begin{proof}
Root the quotient tree arbitrarily. For each parent edge
record the numbers $s,r$ of occupied sites in its child and
parent ports, respectively. Retain the edge if $s>0$, even if
$r=0$. Put
\[
 U=\sum s,\quad
 J=\#\{s=k\},\quad R=\#\{r=k\},\quad t=\#\{s=r=k\}.
\]
The $t$ full child ports in the last count are disjoint,
since each line has at most one parent edge. Write $F$ for
the total number of full ports in $K$, allowing overlaps.
Then
\begin{equation}\label{eq:portCounts}
 U+F-J\le M,\qquad J+R\le2F .
\end{equation}
Indeed a line containing $m$ sites of $K$ and $f>0$ full
ports has $m\ge f+k-1$. Count the starts and the last
$k-1$ sites of the rightmost port. Thus
$s+f-\ind_{\{s=k\}}\le m$, taking $s=0$ for an absent
parent edge. The inequality holds for $f=0$ as well. The
second bound counts incidences, since exactly two vertical
edges use a given port.

For $s,r\in\{0,\ldots,k\}$ we have
\begin{align*}
 sr+k\ind_{\{s=k\}}&\le ks+k\ind_{\{s=r=k\}},\\
 sr&\le(k-1)(s+\ind_{\{r=k\}})+\ind_{\{s=r=k\}} .
\end{align*}
Both follow by separating $r=k$ from $r<k$. Sum over the
retained edges, using $E=\sum sr$ and \eqref{eq:portCounts}.
The first inequality gives $k(F-t)\le kM-E$. The second
uses $U+R\le M+F$ to give $E\le(k-1)(M+F)+t$. Hence
\[
 M-kt\le kM-E+(k-1)(F-t)
 \le \frac{2k-1}{k}(kM-E),
\]
as required.
\end{proof}

\begin{proposition}\label{prop:axisFinite}
One has $a=2k$ and $\iota_E=2k^2-2k$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:gateEstimate} gives $E\le kM$. The union of
the ports at $1,v,\ldots,v^{n-1}$ has $kn$ vertices and
$k^2(n-1)$ edges.
\end{proof}

\subsection{From cells to packings and back}
Under an invariant finite-cell law, a bounded equivariant
value at the identity has the same expectation as its average
over the identity cell. This follows by sending the value
equally to every site in its cell. Invariance equates expected
outflow and inflow by pairing each displacement with its
inverse. We will use this observation also for values depending
on other cells.

\begin{proposition}\label{prop:packingUpper}
If $\rho_L(T)\le\rho$ for every packing $T$ at a fixed
$L\ge1$, then every invariant finite-cluster bond law of
expected degree $q$ satisfies
\[
 2k(1-\rho)\le(2k-1)(2k-q).
\]
\end{proposition}
\begin{proof}
In each finite cell use its vertices to select a root
equivariantly for Lemma~\ref{lem:gateEstimate}. Indeed a
nonempty finite set has trivial stabilizer under shifts of a
free group, as a power of any stabilizer would fix a vertex.
Choose one root per orbit of finite sets and translate.
This is measurable by countability. Mark the $t$ child ports
from the proof of the lemma. Together the marked ports form a
packing on every horizontal line, also across distinct cells.
For the line of the identity, the probability $p$ that the
identity is covered equals the expected fraction covered in
any $L$ consecutive positions, by invariance under right
multiplication by $u$. Thus $p\le\rho$.

Apply the averaging observation to the indicator of coverage
and to the internal degree. Their cell averages are $kt/M$
and $2E/M$. Divide \eqref{eq:capacity} by $M/2$ and take
expectations. This gives the asserted inequality with $p$ in
place of $\rho$ and the expected internal degree in place of
$q$. Completing the bonds inside the cells only increases
the degree, so the bound holds for $q$ and hence for $b$.
\end{proof}

\begin{proposition}\label{prop:packingLower}
For any finite $A$ containing $0$, a packing $T$ with
$T+P=T$, $P\ge1$, gives, for every $n\ge1$, a periodic
finite-cell law of expected internal degree at least
\[
 [2+(2k-2)\rho_P(T)](1-1/n).
\]
\end{proposition}
\begin{proof}
Write $\alpha,\beta$ for exponent sums of $u,v$,
respectively. Add a uniform offset modulo $P$ to $\alpha$
and an independent uniform offset modulo $n$ to $\beta$.
At each $x$ with shifted $\alpha$ in $T$ take $P(x)$ as a
block. Every uncovered point is a singleton block with
itself as start. On each horizontal line the blocks
partition the sites by the packing condition.

Along each vertical line of starts, the block type is
constant because $\alpha(vx)=\alpha(x)$. Cut into runs of
$n$ successive starts, beginning at shifted $\beta$ equal
to zero modulo $n$. Take as a cell the union of the blocks
in one run. Right translations permute the offsets, so this
is a periodic law. For block size $m$ the cell contains
$mn$ vertices and at least $m^2(n-1)$ edges. The identity
lies in a packed block with probability $\rho_P(T)$.
Averaging gives the claim.
\end{proof}

\subsection{A finite test}
Newman's periodicity theorem \cite{Newman} gives an elementary
exponential period bound. See \cite{LZ} for stronger bounds.
We give the finite-window argument needed here.

\begin{lemma}[Newman's bound]\label{lem:tilePeriod}
For finite $A$ put $D=\max A$, with $D=0$ for the empty
set. Then $A$ tiles $\Z$ if and only if it has a tiling
with period at most $2^D$.
\end{lemma}
\begin{proof}
It suffices to have a packing covering $0,\ldots,2^D-1$.
For such a packing record at each
$i=0,\ldots,2^D$ the binary string of starts in $[i-D,i)$.
Equal strings occur at $i<j$. Repeat the starts in $[i,j)$
with period $j-i$. The repeated string agrees with the
original one throughout $[i-D,j)$. To see this before $i$,
shift forward by $j-i$ repeatedly, using equality of the
recorded strings at every step. The covering multiplicity
at each position of $[i,j)$ depends only on this extended
string, hence is one. Periodicity gives a tiling.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tilingCriterion}]
Proposition~\ref{prop:axisFinite} gives the finite bound.
Rationality and periodic approximation follow from
Theorem~\ref{thm:virtuallyFree}. For a tile, Lemma~\ref{lem:tilePeriod} and
Proposition~\ref{prop:packingLower} imply $b\ge2k$. If
$A$ fails to tile, every packing misses at least one of the
first $2^D$ sites. Proposition~\ref{prop:packingUpper} with
$\rho=1-2^{-D}$ gives $b<2k$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:packingBounds}]
The upper bound on $2k-b$ follows by letting $n$ tend to
infinity in Proposition~\ref{prop:packingLower} and taking
the supremum over periodic packings. For the lower bound,
keep the starts of an arbitrary packing in $[-D,L)$ and
repeat them every $L+2D$ sites. Their translates fit in
$[-D,L+D)$ and cover the same sites in $[0,L)$. This gives
\[
 \rho_L(T)\le\delta(1+2D/L).
\]
Use Proposition~\ref{prop:packingUpper} and let $L$ tend to
infinity. The assertion on equality follows from
Theorem~\ref{thm:tilingCriterion}.
\end{proof}

\begin{corollary}\label{cor:rankTwo}
For $A=\{0,1,3\}$ the set $A$ does not tile, the graph has
degree $18$, and
\[
 \iota_E=12,\qquad a=6,\qquad 5\le b\le57/10 .
\]
\end{corollary}
\begin{proof}
Since $A-A$ contains $1,2,3$, distinct starts in a packing
are at least four apart. The set $4\Z$ attains this spacing,
so $\delta=3/4$. Apply Corollary~\ref{cor:packingBounds}.
\end{proof}

The integer computation is a special case of the result
of Frankl, Kupavskii and Sagdeev \cite{FKS} on packings by
triples. The invariant threshold requires a different
optimization, as the following calculation shows.

\section{An exact threshold in rank two}\label{sec:sharp}

Simply stacking the best packing and its singleton holes
as in Proposition~\ref{prop:packingLower} gives degree
approaching $5$. We obtain a larger value by joining
pairs and singletons to long horizontal intervals. The
upper bound uses a charge for the unique hole inside each
isolated triple.

\subsection{A charge on line pieces}

\begin{proposition}\label{prop:chargeUpper}
Every invariant finite-cluster bond law has expected degree
at most $104/19$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:tilingCriterion} it suffices to bound
periodic partitions, although the charge argument works for
any invariant finite-cell law. In each cell $K$ take
its pieces on the horizontal lines. Work in integer
coordinates increasing in the $u$ direction on each line.
Call a piece \emph{special} if it is exactly $x+A$, and
assign it the witness $x+2$ in another piece. Distinct
witnesses on a given line are at least four apart, since the
special triples are disjoint. A witness cannot lie in any full
port within its own piece. Indeed any translate containing
$x+2$ meets $x+A$, by checking the possible starts
$x+2,x+1,x-1$.

Give every internal edge of $K$ weight $19$. Root the
quotient tree and use the notation $s,r$ for the occupied
port sizes at the child and parent of each tree edge.
The table gives charges for incident pieces.
\[
 \begin{array}{c|rrrr}
 i&0&1&2&3\\ \hline
 W(i)&0&0&1&26\\
 H(i)&0&37&88&145\\
 H(i)-W(i)&0&37&87&119
 \end{array}
\]
For each tree edge, $19sr\le W(r)+H(s)$, as is seen by
maximizing $19sr-W(r)$ for each $s$. Charge $W(r)$ to the
parent piece and $H(s)$ to the child piece, with zero
charge to a missing piece. Thus a piece pays at most twice
the sum of $W$ over its ports plus one supplement $H-W$,
since it has at most one parent edge.

For a piece $M$ write $m=|M|$, $w$ for the number of
witnesses in $M$, and $F,G$ for the numbers of starts
whose ports meet $M$ in three or two sites, respectively.
Each point lies in three ports, so $3F+2G\le3m$. We claim
that the piece pays at most
\begin{equation}\label{eq:tripleCharge}
 52m+15\ind_{\{M\text{ special}\}}-15w.
\end{equation}
Here are the cases.
\begin{itemize}
\item If $F=G=0$ the charge is at most $37$, and $w\le m$.
If $F=0$, $G>0$ and $m\ge3$, the bound
$2G+87\le3m+87\le37m$ suffices.
\item If $F=0$, $G>0$ and $m=2$, then $G=1$. In fact two
distinct translates of $A$ meet in at most one site, since
the positive differences in $A$ are distinct. The two sites
are at distance at most three, so $w\le1$. The bound is
$2+87=89=52\cdot2-15$.
\item A special piece has $F=1$, $G=w=0$ and pays at most
$52+119=171=52\cdot3+15$.
\item In the remaining case $F>0$ and $e=m-F\ge3$.
For $F=1$ this follows because the piece is not special.
For $F\ge2$ the full ports cover the $F$ starts, the two
sites above the last start in its port, and one further
site. Namely, from the penultimate start take offset $1$
if the gap to the last start is at least two, and offset
$3$ if the gap is one.

Witnesses avoid the union of the full ports, so $w\le e-2$.
In this remaining case $e\ge3$ and $2G\le3e$, whence
\[
 52m-(52F+2G+119)\ \ge\ 49e-119\
 \ge\ 15(e-2)\ \ge\ 15w .
\]
This proves the claim.
\end{itemize}
Sum \eqref{eq:tripleCharge} over the pieces of $K$.
With $N$ the number of special starts and $W_K$ the number
of witnesses in $K$, it gives
\[
 19|E(X[K])|\le52|K|+15(N-W_K).
\]
Divide by $|K|$ and use cell averaging. At the identity
the probabilities of being a special start and being a
witness agree by translation through two horizontal steps.
Thus the last term cancels in expectation, proving the
bound.
\end{proof}

\subsection{Realization by finite permutations}

\begin{proposition}\label{prop:trackLower}
For every $n\ge1$ a periodic law has expected internal
degree at least $(104/19)(1-1/n)$.
\end{proposition}
\begin{proof}
Take the states
\[
 B,\qquad D_i^\pm\ (i\in\Z/5\Z),\qquad
 S_i^\pm\ (i\in\Z/4\Z).
\]
Let $\pi$ be the permutation action of $F_2$ in which $u$
increments each subscript and fixes $B$, and $v$ is the cycle
\[
 \big(B\ D_1^+\ S_2^+\ S_2^-\ D_1^-\big)
\]
fixing the other states. Color $x$ by $\pi(x)\xi$ for a
uniform initial state $\xi$. Use the following disjoint
blocks.
\begin{itemize}
\item A start $z$ colored $D_0^\pm$ or $S_0^\pm$ takes
its whole port $P(z)$, covering the three positions with
subscripts $0,1,3$ in its horizontal cycle.
\item A start $z$ colored $B$ takes itself and, for each
$\epsilon=\pm1$, the pair and singleton
\[
 \{u v^\epsilon z,u^3v^\epsilon z\},\qquad
 \{v^{2\epsilon}z\}.
\]
These have colors $D_2^\epsilon,D_4^\epsilon,S_2^\epsilon$.
\end{itemize}
Each state occurs in precisely one role. A vertex recovers
its start by undoing the indicated word, so the blocks
partition the group. Triple starts continue along vertical
lines because $v$ fixes their states. The $B$ starts
continue along horizontal lines because $u$ fixes $B$.
Cut each line of starts into runs of $n$ using the sum of
the two exponent sums modulo $n$ with one independent
uniform offset. The sum increases by one along either
positive generator. Unions of blocks in runs give a periodic
law, since a right translation just permutes the initial
state and the offset.

A cell of triples contains at least $9(n-1)$ edges on
$3n$ sites. A cell of $B$ blocks has $7n$ sites. For each
sign, the internal edges from the horizontal $B$ sites to
the pairs number at least
\[
 2\big(n+(n-1)+(n-3)_+\big).
\]
Indeed, a pair at $v^\epsilon z$ sees the occupied sites
of $P(z)$ at offsets $0,1,3$ along the run. From each
pair to its singleton there are two further edges, giving
$2n$ per sign. Both signs together thus give at least
$16(n-1)$ edges.

The identity lies in the two cell types with probabilities
$12/19$ and $7/19$. Cell averaging gives the lower bound
\[
 \left(\frac{12}{19}\cdot6+\frac7{19}\cdot\frac{32}7\right)
 (1-1/n)=\frac{104}{19}(1-1/n).
 \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rankTwoExact}]
Combine Corollary~\ref{cor:rankTwo} with
Propositions~\ref{prop:chargeUpper} and~\ref{prop:trackLower}.
The strict improvement argument in Section~\ref{sec:cubic}
rules out attainment.
\end{proof}

\section{Discussion}
\subsection{Open questions and directions}
How close to the lower curve can one come at a prescribed degree
$d$? For $a/d$ in a compact subinterval of $(0,1)$,
Theorem~\ref{thm:strictBound} gives a polynomial lower bound on
the distance. The construction with many copies of a label uses
very large degrees. It would be useful to determine the right
order of the distance. A related question asks which interior
points occur exactly, possibly in every sufficiently large degree.
For the distinct joint range of the normalized edge Cheeger
constant and random walk speed, see \cite{Blanchi}.

Which groups admit generating sets with $b<a$? What
characterizes equality for general generating sets on a fixed
free group? The tiling criterion suggests testing the compatibility
of nearly optimal finite pieces on simpler subgroups.

Which groups have a rational polytope for every closed marginal
set $\ol{\F(q)}$? The obstruction in
Section~\ref{sec:marginals} does not cover the fundamental groups
of closed hyperbolic surfaces. Even when a marginal set fails to be polyhedral, the
particular objective \eqref{eq:virtDegree} may have a simple
answer. Is there an explicit Cayley graph for which the bond
threshold $b$ is irrational? For cubic graphs, how large can
$a-b$ be? For the family \eqref{eq:generators}, can one give a
formula for $b$ for all triples $A$?

\subsection{AI use}
Generative AI was used extensively for the mathematical
development, literature searches, verification of arguments,
writing, computational tests and Lean formalization. This
includes the constructions, the threshold inequalities and
the arguments for the finite programs. No human verification
is claimed.

\subsection{Lean formalization}
The Lean~4 library \texttt{FiberBound}~\cite{leanFiberBound}
uses finite symmetric generating sets and a bijection from the
group to the vertex set that transports adjacency. It proves
the main theorem with the explicit semidirect product. Bond
laws and finite partitions are related by
Lemma~\ref{lem:completion}. For arbitrary bonds, the event of
an infinite cluster at a vertex is expressed by infinitude of
the set reachable along open edges. The formalization proves
the full interval, including its endpoint conventions, the
bounds from random priorities, the maximization of $L$ and the Cartesian product
formulas. The limit theorems use positive tolerances and
integer degree bounds, with uniformity in the point for
Theorem~\ref{thm:uniformRegion}.

The formalization uses an explicit free
subgroup and transversal for Theorem~\ref{thm:virtuallyFree}.
The separate program and projection results use a Cayley
chart in free coordinates with every right shift induced by a
translation. This suffices since the shift subgroup acts
freely with one orbit per home position. Invariant laws are
represented on probability spaces with measurable
measure-preserving bijections transporting their coordinates.
One may take the canonical partition or edge space with its
translation action, restricted to the invariant conull set of
finite cells or finite clusters. The program statements give
rational witnesses and extrema. The marginal statements give
compactness, the closure equalities for the displayed rational
projection, and the rational optimization assertion. Finite
enumeration of the input tables is described in the text.
The rank-two statements use the free group on a binary
alphabet, the generators \eqref{eq:generators} and integer
packings, with $0\in A$ and $\gcd A=1$. The exact example uses
the displayed finite permutation action. The reduction by
translation and dilation, the even-word subgroup of $T$,
the grammar observation, and the
consequences for amenable relations and the square lattice are
supplementary arguments in the text.
The identification of the semidirect product in
Section~\ref{sec:tree} with $H*C_2$ and the interpretation in
terms of unimodular networks are in the text. The conditional
example in Section~\ref{sec:interval} is a supplementary
argument in the paper.

\end{document}